\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Arithmetic easiness V: quaternionic similarity and rational models},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Arithmetic easiness\\V: quaternionic similarity and rational models}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
The free orthogonal quantum group $O_4^+$ has arbitrarily large families of distinct rational forms which are isomorphic at every completion of $\mathbb Q$ and compact at infinity. We construct examples of discriminant $7$ with the same projective form and distinguish them by their Lie algebras of derivations. We count the global similarity classes of skew-Hermitian forms with prescribed local classes over a quaternion division algebra. On a fixed Azumaya order an affine condition detects the classes admitting integral models.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\textit{2020 Mathematics Subject Classification.} 11E39 (11E57, 16K20, 16T05).\\
\textit{Key words.} Quaternion algebra, similarity, free orthogonal quantum group, Hasse principle.
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{0pt plus 1.5pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How many rational forms of $O_4^+$ can look the same over $\mathbb R$ and every $\mathbb Q_p$? Take the quaternion algebra $D=(-1,57)_{\mathbb Q}$, with $i^2=-1$, $j^2=57$ and $ij=-ji$. Consider
$$
H=\begin{pmatrix}i&0\\0&8i+j\end{pmatrix},\qquad
K=\begin{pmatrix}3i&0\\0&8i+j\end{pmatrix}
$$
Can a change of basis and a scalar absorb the factor $3$ in the first entry?

Write $P^*=\bar P^t$ for the quaternionic adjoint. The equation
$$K=\lambda P^*HP,\qquad P\in GL_2(D),\qquad \lambda\in\mathbb Q^\times$$
has solutions over every completion of $\mathbb Q$, yet none over $\mathbb Q$. At infinity both matrices give positive definite quadratic forms of dimension $4$.

What does this have to do with $O_4^+$? The matrix $H$ gives an orthogonal involution
$$\sigma_H(X)=H^{-1}X^*H\qquad (X\in M_2(D))$$
and hence a rational form $B_H$ of the polynomial Hopf algebra $\mathbb C(O_4^+)$. Reconstruction~\cite{series1,series2} gives $B_H\simeq B_K$ exactly when $H$ and $K$ are similar.

For a Hopf form $B$ write $P B$ for its projective form and $\mathfrak d(B)$ for its Lie algebra of derivations at the counit. After splitting, $P B$ is generated by the products $u_{ij}u_{kl}$ of fundamental coefficients. Which of these constructions can distinguish our rational forms?

{\samepage
\begin{introtheorem}[Compact rational forms]
For every $m\ge1$ there are rational Hopf forms $B_1,\ldots,B_m$ of $O_4^+$, compact at infinity, with the same underlying central simple algebra and discriminant $7$. For $i\ne j$ we have
$$
\begin{aligned}
B_i\otimes\mathbb Q_v&\simeq B_j\otimes\mathbb Q_v &&\text{for every place }v\\
P B_i&\simeq P B_j &&\text{over }\mathbb Q\\
\mathfrak d(B_i)&\not\simeq\mathfrak d(B_j) &&\text{over }\mathbb Q
\end{aligned}
$$
In particular the $B_i$ are pairwise nonisomorphic over $\mathbb Q$.
\end{introtheorem}
\par}

Replace $8$ by a positive multiple $a$ of $4$ prime to $7$, and $57$ by $a^2-7$. Then $(ai+j)^2=-7$ throughout the family. Suppose there is at least one division prime. Each prime $p=3\ (4)$ dividing $a^2-7$ to odd order gives a binary choice, with simultaneous complementation of all choices giving the same class. For instance
$$
\begin{array}{|c|c|c|c|}\hline
a&a^2-7&\text{Division primes}&\text{Rational classes}\\ \hline
8&57&3,19&2\\
692&478857&3,19,31,271&8\\ \hline
\end{array}
$$
In both cases the centroid of the Lie algebra is $\mathbb Q(\sqrt7)$. The $2$ places of this field over each division prime distinguish the $2$ choices.

Let $F$ be a global field of characteristic different from $2$. For forms, write $\simeq$ for isometry and $\sim$ for similarity. For a nonsingular skew-Hermitian form $h$ over a quaternion division algebra $D/F$, put
$$\mathcal S_F(h)=\{g:g_v\sim h_v\text{ for every }v\}/\sim$$
where the quotient is by global similarity. Starting from $g_v\simeq\lambda_v h_v$ for every $v$, we ask
$$
\begin{aligned}
&\text{Is there a single }\lambda\in F^\times\text{ with }g_v\simeq\lambda h_v\text{ for all }v?\\
&\text{For such a }\lambda\text{ do we have }g\simeq\lambda h\text{ over }F?
\end{aligned}
$$
The first question already has a negative answer for $\langle i,j\rangle$ and $\langle 2i,j\rangle$ over $(21,777)_{\mathbb Q}$, with division places $3,7$ and real signature $(2,2)$.

We start from the isometry theorem of Scharlau~\cite{formScharlau} and the similarity results of Lewis, Unger and Van Geel~\cite{formLUG}. We count the entire local similarity class and give representatives by changing a single diagonal entry.

{\samepage
\begin{introtheorem}[The similarity fiber]
Let $D$ have $s$ division places. For $h=\langle i_1,\ldots,i_r\rangle$ with nonzero pure quaternion entries put $\delta=\prod_j i_j^2$ modulo squares. Then
$$
\#\mathcal S_F(h)=
\begin{cases}
2^{s-2} & \delta\in F^{\times2}\\
2^{\max(0,s-b-1)} & \delta\notin F^{\times2}
\end{cases}
$$
where $b$ counts the division places at which $\delta$ is nonsquare.
\end{introtheorem}
\par}

Let $J$ be the set of division places where $\delta$ is a square. Labels lie in $\mathbb F_2^J$ modulo constants. For a global square we keep only vectors of even sum.

{\samepage
\begin{introtheorem}[Change of field]
For a finite separable extension $K/F$ put
$$T_K=\{v\in J:[K_w:F_v]\text{ is odd for some }w\mid v\}$$
$2$ classes with labels $x,y$ coincide over $K$ exactly when $x-y$ is constant on $T_K$. Among quadratic extensions with $\#T_K\le2$, the least number needed to distinguish all classes jointly is $\log_2\#\mathcal S_F(h)$.
\end{introtheorem}
\par}

For several forms the changes of basis may be independent while the scalars are related. For instance, can one use the same scalar for every form? Consider a list $h=(h_i)_{1\le i\le m}$ over finite separable extensions $F_i/F$. We allow even-dimensional quadratic forms, Hermitian forms over quadratic extensions and skew-Hermitian forms over quaternion division algebras.

{\samepage
\begin{introtheorem}[Common multipliers]
For an integer matrix $M=(m_{ij})$ with $k$ columns impose
$$g_i\simeq l_i(x)h_i,\qquad l_i(x)=\prod_{j=1}^k x_j^{m_{ij}},\qquad x\in(F^\times)^k$$
with one common $x$, and locally one $x_v$ at each place of $F$. The global classes in the local class of $h$ form an explicitly computable finite $\mathbb F_2$-vector space with origin $h$. Restriction to every odd-degree separable extension is injective.
\end{introtheorem}
\par}

For a single common scalar over $F$ we obtain a Hasse principle for lists of quadratic and quadratic-extension Hermitian forms of the indicated kinds. Already $2$ quaternion lines can fail this test. We can also require the scalars to be norms, or more generally values of characters.

{\samepage
\begin{introtheorem}[Affine multipliers]
Let $J$ be an affine group scheme of finite type over $F$ with homomorphisms $\lambda_i:J\to\operatorname{Res}_{F_i/F}\mathbb G_m$. Use the factors $\lambda_i(x)$ for $x\in J(F)$ and similarly over every $F_v$. The fiber $\mathcal S_J(h)$ fits into an exact sequence of finite binary vector spaces
$$0\to K_{\rm iso}\to\mathcal S_J(h)\to K_{\rm mult}\to0$$
Here $K_{\rm mult}$ measures the obstruction to one global multiplier giving local isometries. The kernel $K_{\rm iso}$ is a quotient of the even-sum vectors on the division places of each quaternion algebra. For commutative $J$, restriction in odd separable degree is injective. For induced tori both terms admit an explicit binary matrix test.
\end{introtheorem}
\par}

Over number fields we compute both terms from the structure of the multiplier group. Cyclic decomposition groups reduce the valuations to a finite table. Over global function fields of odd characteristic we need extra hypotheses on smoothness and the radical.

Which rational classes have a model on a fixed order? The reduced norm criterion of~\cite{series4} turns this into an affine equation in a finite ideal class group. Over $\mathbb F_3(t)$ we exhibit $2$ rational classes with the same local types of which exactly one occurs on the specified order.

The paper is organized as follows. Section 1 constructs the $2$ compact models. Sections 2-4 give the local calculations, the count and the restriction law. Sections 5-6 treat common multipliers. Sections 7-8 apply the results to $O_N^+$ and give the compact families. Sections 9-10 study derivations and word reversal for the projective versions. Section 11 treats integral models, and Section 12 gives computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{A pair of rational models}
\label{p:first}

How can we change the rational structure on $\mathbb C(O_4^+)$ while keeping all its local forms? We want the usual star on the $16$ fundamental coefficients $u_{ij}$ at infinity. This puts a restriction on the real signature. For instance, for $\langle i,j\rangle$ with $i^2=21$ and $j^2=777$, both real binary blocks have negative determinant. The signature is $(2,2)$. We want $(4,0)$.

We recall the description by pairs from~\cite{series2,GL,OB}. Let $F$ have characteristic different from $2$. An orthogonal pair consists of a central simple algebra $A$ of degree $N\ge2$ and an involution $\sigma$ such that
$$(A,\sigma)_{\bar F}\simeq(M_N(\bar F),{}^t)$$
For a basis $(a_j)$ of $A$ with dual basis $(a_j^*)$, the canonical element is
$$U=\sum_j a_j\otimes a_j^*\in A\otimes A^*$$
We view $A^*$ in degree $1$ of its tensor algebra.

{\samepage
\begin{definition}
The Hopf algebra $B(A,\sigma)$ has generators $A^*$ and relations given by the coefficients in the first factor of
$$U^\sigma U=UU^\sigma=1,\qquad U^\sigma=(\sigma\otimes{id})U$$
Its coproduct, counit and antipode are given on the image of the canonical element by
$$({id}\otimes\Delta)U=U_{12}U_{13},\qquad ({id}\otimes\varepsilon)U=1_A,\qquad ({id}\otimes S)U=U^\sigma$$
where the subscripts indicate the tensor factors.
\end{definition}
\par}

Over a field $L$ splitting the pair this gives $B(I_N)=L(O_N^+)$, with $u^tu=uu^t=I_N$. By the classification in~\cite{series2} we have
$$B(A,\sigma)\simeq B(A',\sigma')\quad\Longleftrightarrow\quad (A,\sigma)\simeq(A',\sigma')$$
as Hopf algebras and as algebras with involution, respectively.

For $A=M_m(D)$ with $D$ quaternionic, write $P^*=\bar P^t$ using quaternion conjugation. Orthogonal involutions on $A$ are adjoints of skew-Hermitian forms~\cite{kmr}.

{\samepage
\begin{definition}
For a quaternion algebra $D$ over $\mathbb Q$ with conjugation $x\to\bar x$ and an invertible skew-Hermitian matrix $H\in M_m(D)$, put
$$\sigma_H(X)=H^{-1}\bar X^tH,\qquad B_H=B(M_m(D),\sigma_H)$$
We call $B_H$ a rational form of $O_{2m}^+$ compact at infinity when the real pair is isomorphic to $(M_{2m}(\mathbb R),{}^t)$.
\end{definition}
\par}

The passage to a Hopf algebra forgets exactly the choice of basis and overall scale of the Gram matrix. Indeed,
$$\sigma_{P^*HP}(X)=P^{-1}\sigma_H(PXP^{-1})P,\qquad \sigma_{\lambda H}=\sigma_H$$
for $P\in GL_m(D)$ and $\lambda\in\mathbb Q^\times$. By Skolem-Noether every automorphism of $M_m(D)$ is inner, and matrices defining the same adjoint differ by a central scalar. Thus $B_H\simeq B_K$ exactly when $K=\lambda P^*HP$. The same calculation works after extension of scalars.

When the pair is split at infinity, $B_H\otimes\mathbb R\simeq\mathbb R(O_{2m}^+)$. Word reversal $r$ fixes the entries of $u$. It reverses products, preserves the coproduct and satisfies $r^2=id$. Every change $u\to P^{-1}uP$ commutes with $r$, as is seen on the generators. Hence $r$ descends to $B_H$. On complexifying we put
$$(x\otimes z)^*=r(x)\otimes\bar z$$
and recover the compact star $u_{ij}^*=u_{ij}$. Positivity comes from the real identification. Word reversal alone gives no such conclusion.

We can now test a pair of forms by changing a single diagonal entry.

{\samepage
\begin{theorem}[A compact pair]\label{v:pair}
Let $D$ be generated over $\mathbb Q$ by $i,j$ satisfying $i^2=-1$, $j^2=57$ and $ij=-ji$. The matrices
$$
H=\begin{pmatrix}i&0\\0&8i+j\end{pmatrix},
\qquad K=\begin{pmatrix}3i&0\\0&8i+j\end{pmatrix}
$$
give $2$ rational models of compact $O_4^+$. These models are isomorphic with reversal over each completion of $\mathbb Q$, but are nonisomorphic over $\mathbb Q$ even as Hopf algebras.
\end{theorem}
\par}

\begin{proof}
Write $u_0=8i+j$, so $u_0^2=-7$. Over the reals we can take
$$
i=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
j=\sqrt{57}\begin{pmatrix}1&0\\0&-1\end{pmatrix}
$$
With $J=-i$ the $2$ real blocks corresponding to $\langle ci,u_0\rangle$ are
$$
Jci=cI_2,\qquad Ju_0=\begin{pmatrix}8&-\sqrt{57}\\-\sqrt{57}&8\end{pmatrix}
$$
The second block has trace $16$ and determinant $7$. This proves positivity for $c=1,3$.

Since $57=3\cdot19=1\ (8)$ and $3,19$ are both $3$ modulo $4$, the Hilbert symbols give
$$\{v:(-1,57)_v=-1\}=\{3,19\},\qquad \{v:(3,-1)_v=-1\}=\{2,3\}$$
Thus $D$ is division only at $3,19$. To realize $K=\lambda_v P_v^*HP_v$, take $P_v=diag(x_v,y_v)$. The choices are
$$
\begin{array}{|c|c|c|c|}\hline
v & \lambda_v & x_v & y_v\\ \hline
v\ne2,3 &1 & x_v\in\mathbb Q_v[i],\ N(x_v)=3&1\\
3&1&j/\sqrt{19}&1\\
2&3&1&y_v\in\mathbb Q_2[u_0],\ N(y_v)=1/3\\ \hline
\end{array}
$$
In the first row the norm condition follows from $(3,-1)_v=1$. At $3$ we have $19=1\ (3)$ and $\bar x_3 i x_3=3i$. At $2$ the algebra $\mathbb Q_2[u_0]$ splits since $-7=1\ (8)$, so every nonzero scalar is a norm.

Suppose $K$ were isometric to $\lambda H$ over $\mathbb Q$. At a split place the binary blocks of $H$ have determinants $1,7$ modulo squares. Scaling $\langle x,y\rangle$ by $c$ multiplies its Hilbert symbol by $(c,-xy)_v$ and preserves its determinant class. The cross terms in the Hasse invariant therefore cancel. Comparing the scalings of both blocks with that of the first alone gives
$$(\lambda,-1)_v(\lambda,-7)_v=(3,-1)_v,\qquad (\lambda,7)_v=(3,-1)_v$$
at every split place. At $3,19$ the number $7$ is a square because $8^2=7$ modulo both primes and the roots are simple. Hence
$$\{v:(\lambda,7)_v=-1\}=\{2\}$$
contrary to reciprocity. The criterion for $B_H\simeq B_K$ now gives the assertion over $\mathbb Q$. The local isomorphisms respect reversal by descent.
\end{proof}

There is a small point about the matrix size. Our notation $O_4^+$ describes the quantum group after extending scalars. A rational fundamental matrix of size $4$ need not exist. In fact the algebra $M_2(D)$ has index $2$, so the smallest generating matrix over $\mathbb Q$ has size $8$ by \cite{GL}. The fundamental representation of $PO_4^+$, on the other hand, descends to $\mathbb Q$ in both examples.

\section{Similarity and reciprocity}
\label{q:sim}
Throughout the arithmetic argument $F$ is a global field of characteristic different from $2$. We use the notation
$$D=(a,b)_F,\qquad i^2=a,\quad j^2=b,\quad ij=-ji,\qquad H^*=\bar H^t$$
for a quaternion algebra with the specified generators and the conjugate transpose on matrices. Suppose $D$ is division and write $R_D$ for its set of division places. Then $s=\#R_D$ is even and $s\ge2$.

{\samepage
\begin{definition}
For a nonsingular skew-Hermitian form $h$ of positive rank on a right $D$-space write
$$h=\langle i_1,\ldots,i_r\rangle,\qquad a_j=i_j^2,\qquad \delta=\prod_{j=1}^r a_j\ (F^{\times2})$$
with nonzero pure quaternions $i_j$. Set $b=\#\{v\in R_D:\delta\notin F_v^{\times2}\}$. We write
$$g\sim h\quad\Longleftrightarrow\quad g\simeq\lambda h\ \text{ for some }\lambda\in F^\times$$
where $\simeq$ denotes isometry. For local similarity we allow a separate $\lambda_v$ at each place.
\end{definition}
\par}

The discriminant $\delta$ is the signed reduced norm of the Gram matrix. Its square class is independent of the diagonalization and unchanged by scaling.

How many global similarity classes have the prescribed local types of $h$? There are $2$ counting problems. Lewis, Unger and Van Geel~\cite{formLUG} count the similarity classes \emph{within a given local isometry class}. A local similarity, however, permits a different scalar at each place. Can we replace those scalars by one element of $F^\times$?

Write $(x,y)$ for the quaternion class in the Brauer group and $(x,y)_v$ for its local Hilbert symbol, with value $+1$ in the split case. We use the local and global classification of quaternion algebras and the quadratic norm criterion \cite{Voight}. In particular, for a nonsquare $a$ the sets
$$\operatorname{supp}(c,a)=\{v:(c,a)_v=-1\},\qquad c\in F^\times$$
are exactly the finite even subsets of the places where $a$ is nonsquare. Indeed the quaternion algebra with such a prescribed ramification set splits over $F(\sqrt a)$ by local invariants, so it contains that quadratic field and has presentation $(a,c)$. The empty set is obtained with $c=1$. At real places where $a>0$, the signs of $c$ can be adjusted independently by multiplying by a norm, by weak approximation in $F(\sqrt a)$.

We use $2$ local calculations, according to whether the quaternion algebra is division or split.

{\samepage
\begin{lemma}[Quaternion lines]\label{v:lines}
At $v\in R_D$ every scalar multiple of a skew-Hermitian line $\langle i\rangle$ by an element of $F_v^\times$ is isometric to it.
\end{lemma}
\par}

\begin{proof}
Put $a=i^2$. Choose $k$ anticommuting with $i$ and set $d=k^2$. For $z\in F_v[i]^\times$ we have
$$\bar z i z=N(z)i,\qquad \overline{kz}\,i(kz)=dN(z)i$$
Since $(a,d)_v=-1$, these are exactly the $2$ norm cosets. This includes the ramified real case.
\end{proof}

Over a splitting field $L$ of $D$ use the matrices
$$J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad J_r=diag(J,\ldots,J),\qquad \bar X=J^{-1}X^tJ$$
with $r$ blocks in $J_r$. For Gram matrices $H,H'$ the change of basis becomes
$$P^*HP=H'\quad\Longleftrightarrow\quad P^tJ_rHP=J_rH'$$
and every $P\in GL_{2r}(L)$ is allowed. Thus $h$ corresponds to the quadratic form with symmetric matrix $q_h=\bigoplus_j Ji_j$, with block determinants $-a_j$.

For $q=\langle x_1,\ldots,x_{2r}\rangle$ use the additive Hasse invariant $w(q)=\sum_{i<j}(x_i,x_j)$. This lets us compare a change in one entry with a change in all of them.

{\samepage
\begin{lemma}[Scaling]\label{v:scale}
Put $h_c=\langle ci_1,i_2,\ldots,i_r\rangle$ for $c\in F^\times$. Over every splitting field $L$ of $D$ we have
$$
\begin{aligned}
w(\lambda q_h)-w(q_h)&=(\lambda,\delta)\\
w(q_{h_c})-w(q_h)&=(c,a_1)
\end{aligned}
$$
in $\operatorname{Br}(L)$, with $\lambda\in L^\times$.
\end{lemma}
\par}

\begin{proof}
Bilinearity gives $r(\lambda,-1)$ from the diagonal terms and $(\lambda,\det q_h)$ from the mixed terms. Their sum is $(\lambda,\delta)$ since $\det q_h=(-1)^r\delta$ modulo squares. For $h_c$ only the first block changes. Its determinant acquires a factor $c^2$, so all pairings with other blocks are unchanged. Applying the first formula to that block gives $(c,a_1)$.
\end{proof}

These local calculations suffice to produce a pair of forms for which no common scalar exists.

{\samepage
\begin{proposition}\label{form:two}
Let $D=(21,777)_{\mathbb Q}$, with generators $i^2=21$, $j^2=777$, $ij=-ji$. Then $R_D=\{3,7\}$ and
$$h=\langle i,j\rangle,\qquad g=\langle 2i,j\rangle$$
are similar at every completion but are globally nonsimilar.
\end{proposition}
\par}

\begin{proof}
Since $777=21\cdot37$, the Brauer class and the relevant supports are
$$
[D]=(21,-1)+(21,37),\qquad
\begin{array}{|c|c|}\hline
(x,y)&\operatorname{supp}(x,y)\\ \hline
(21,37)&\emptyset\\
(21,-1)&\{3,7\}\\
(2,21)&\{2,3\}\\ \hline
\end{array}
$$
Indeed $37$ is a square at $3,7$, while $13^2=21\ (37)$ and both odd units $21,37$ are $1$ modulo $4$. The odd prime formula gives the second row, with all real symbols split. For the third row use $21=5\ (8)$ and the fact that $2$ is nonsquare modulo $3$ and square modulo $7$.

Away from $2,3$ a norm rescales the first entry by $2$. At $3$ use Lemma~\ref{v:lines} with $k=j$. Explicitly,
$$x=\frac{u}{3}ji,\qquad u^2=-\frac{2}{1813},\qquad \bar x i x=-1813u^2i=2i$$
where the square root exists since $-2/1813=1\ (3)$. At $2$ we have $777=1\ (8)$ and $\mathbb Q_2[j]$ splits. Take
$$y=\frac{3+zj}{4},\qquad z^2=\frac{1}{777},\qquad N(y)=\frac{9-777z^2}{16}=\frac{1}{2}$$
so $\bar y(2j)y=j$. This time we scale all of $h$ by $2$ and undo the change in the second entry.

If $g\simeq\lambda h$ over $\mathbb Q$, at each place away from $3,7$ the scaling formula for the Hasse invariant would imply
$$(\lambda,37)_v=(2,21)_v$$
At $3,7$ the left side is $+1$ since $37$ is a square. It would therefore be $-1$ precisely at $2$, violating Hilbert reciprocity.
\end{proof}

The obstruction persists with just $2$ division places.

{\samepage
\begin{remark}
The discriminant is $37$ modulo squares. Comparing the global field with the $2$ division places gives
$$37\in\mathbb Q_3^{\times2},\qquad 37\in\mathbb Q_7^{\times2},\qquad 37\notin\mathbb Q^{\times2}$$
This is the exception in the $2$-place criterion of Lewis, Unger and Van Geel~\cite{formLUG}. For a globally nonsquare discriminant their criterion requires it to remain nonsquare at some division place.

The rank in this example is minimal. Indeed, the rank-one construction suggested in the proof of Proposition 2.18(b) of~\cite{formLUG} cannot apply here. For a line $\langle i\rangle$ the algebra $F_v[i]$ at a division place is a quadratic field, so $i^2$ is nonsquare there. The diagonal pair of Proposition~\ref{form:two} realizes the obstruction in rank $2$.
\end{remark}
\par}

The program \texttt{integral4.py} checks the local symbols and the $2$ explicit basis-change equations to high precision. The obstruction uses the product over all places, including those at which the algebra is division.

\section{Counting similarity classes}
\label{iv:count}
Keep the notation of Section~\ref{q:sim}. When does a change of scalar bring us back to the local isometry class of $h$? Lewis, Unger and Van Geel~\cite{formLUG} give such a scalar when $b>0$. Over $\mathbb Q$ with exactly $2$ odd ramified primes and no other ramification, Pawelzik obtained the parity test and the doubling in the exceptional case. We give a uniform count over global fields.

{\samepage
\begin{definition}
For a skew-Hermitian form $h$ over $D$ write
$$\mathcal S_F(h)=\{g:g_v\sim h_v\text{ at every place }v\}/\sim$$
For such a $g$ choose $g_v\simeq\lambda_v h_v$ and put
$$P(g,h)=\{v\notin R_D:(\lambda_v,\delta)_v=-1\}$$
Thus $P(g,h)$ records the split places where the multiplier changes the Hasse invariant.
\end{definition}
\par}

By Lemma~\ref{v:scale} this set is independent of the local choices. It is finite since the split quadratic forms can be taken unimodular at almost every finite place. More explicitly, away from finitely many places a quaternion order is a matrix algebra over the valuation ring and both Gram matrices and their inverses are integral. At odd such places the $2$ unimodular forms diagonalize with unit entries, whose Hilbert symbols are trivial.

{\samepage
\begin{lemma}\label{form:patch}
For $g$ locally similar to $h$, the condition
$$\exists\,\lambda\in F^\times\quad\forall v\qquad g_v\simeq\lambda h_v$$
holds exactly when $b>0$ or $\#P(g,h)$ is even.
\end{lemma}
\par}

\begin{proof}
Necessity follows by reciprocity. If $\#P$ is odd and $b>0$, add one ramified place of nonsquare discriminant to $P$. Otherwise use $P$ itself when it is even. Realize this even set as $\operatorname{supp}(\lambda,\delta)$, using $\lambda=1$ initially if $\delta$ is a global square. At split real places with $\delta<0$ the symbol already fixes the sign of $\lambda$. At the remaining split real places adjust its sign to that of $\lambda_v$ by a norm, or by weak approximation directly if $\delta$ is a square. At split finite places the scaling formula now gives equality of the Hasse invariants. Dimensions and determinant classes agree by local similarity, so the local quadratic forms are isometric \cite{formScharlau}. At division places all scalar multiples of $h_v$ are isometric. This proves sufficiency.
\end{proof}

Locally similar forms have the same global discriminant, since the completions detect square classes. For $b=0$, reciprocity shows that the parity
$$\varepsilon(g,h)=\#P(g,h)\ (2),\qquad \varepsilon(f,h)=\varepsilon(f,g)+\varepsilon(g,h)\ (2)$$
is unchanged by global rescaling. If $\delta$ is a square, this parity is always zero.

{\samepage
\begin{lemma}[An odd representative]\label{v:odd}
If $b=0$ and $\delta\notin F^{\times2}$, we can order the diagonal entries of $h$ and choose $c\in F^\times$ so that $h_c$ is locally similar to $h$ and $P(h_c,h)$ consists of a single place.
\end{lemma}
\par}

\begin{proof}
Choose a finite $w\notin R_D$ where $\delta$ is nonsquare, by Chebotarev~\cite{Neukirch,Rosen}. Reorder so that $a_1$ is nonsquare at $w$. It is also nonsquare at every division place since $i_1$ is a noncentral pure quaternion. Fix $v_0\in R_D$ and choose
$$\operatorname{supp}(c,a_1)=\{v_0,w\},\qquad (\lambda_w,\delta)_w=-1$$
At $v_0$ use Lemma~\ref{v:lines}. Away from $v_0,w$ a norm gives the isometry. At $w$, Lemma~\ref{v:scale} gives the same change in Hasse invariant for $(h_c)_w$ and $\lambda_w h_w$. Local classification gives their isometry, so $P(h_c,h)=\{w\}$.
\end{proof}

We can now count the similarity classes. For a given $h$ we use the same diagonal entry throughout the construction.

{\samepage
\begin{theorem}[Number of similarity classes]\label{form:count}
For a quaternion division algebra with $s$ division places, we have
$$
\#\mathcal S_F(h)=\begin{cases}
2^{s-2} &\text{if }\delta\in F^{\times2},\\
2^{\max(0,s-b-1)} &\text{if }\delta\notin F^{\times2}
\end{cases}
$$
All classes have representatives obtained from $h$ by multiplying one diagonal entry by a scalar, with a suitable choice of the entry.
\end{theorem}
\par}

\begin{proof}
We first make the count of Lewis, Unger and Van Geel~\cite{formLUG} explicit within the local isometry class of $h$. By the isometry theorem of Scharlau~\cite{formScharlau}, it contains $2^{s-2}$ global isometry classes. We pass to a generic splitting field to distinguish explicit representatives. For the general problem of comparing orthogonal involutions over such fields see Qu\'eguiner-Mathieu and Tignol~\cite{QMT}.

For each even $U\subset R_D$ choose $\operatorname{supp}(c,a_1)=U$. The form $h_c$ is locally isometric to $h$. Let $L$ be the function field of the Severi-Brauer conic of $D$. Amitsur's theorem~\cite{GS} gives
$$\ker\big(\operatorname{Br}(F)\to\operatorname{Br}(L)\big)=\{0,[D]\}$$
By Lemma~\ref{v:scale}, $w(q_{h_c})-w(q_h)$ over $L$ is the image of $(c,a_1)$. $2$ such images agree precisely for equal or complementary supports. Thus the invariant takes $2^{s-2}$ values and exhausts the isometry count.

A scalar preserving the local isometry class translates the invariant by the image of $(\lambda,\delta)$. Its support is an even subset of
$$R'=\{v\in R_D:\delta\notin F_v^{\times2}\},\qquad \#R'=b$$
Conversely we can realize any such subset, arranging positive signs at the split real places as in Lemma~\ref{form:patch}. The image acts freely by translations. Complementation identifies $2$ supports in $R'$ only when $R'=R_D$. Dividing the isometry count by the order of the image gives
$$
\begin{array}{|c|c|c|}\hline
 &\text{Order of the image}&\text{Similarity classes in the local isometry class}\\ \hline
b=0&1&2^{s-2}\\
0<b<s&2^{b-1}&2^{s-b-1}\\
b=s&2^{s-2}&1\\ \hline
\end{array}
$$
By Lemma~\ref{form:patch} the table accounts for every class except those of odd parity when $b=0$. These occur exactly when $\delta$ is globally nonsquare. Repeat the count from the representative of Lemma~\ref{v:odd}. We can use the same diagonal entry since $(ci_1)^2=c^2a_1$. This doubles the first count in precisely that case.
\end{proof}

To maximize the count for a fixed rank, we must minimize the number of division places where the discriminant is nonsquare.

{\samepage
\begin{corollary}[Fixed rank]\label{v:rank}
For fixed $D$ let $f$ be the number of its ramified finite places and $\rho=s-f$. For quaternion rank $r\ge2$ we have
$$\max_{\operatorname{rank}h=r}\#\mathcal S_F(h)=2^{\max(0,s-\gamma-1)},\qquad
\gamma=\begin{cases}0&r\text{ even}\\ \rho&r\text{ odd}\end{cases}$$
All integers $b$ between $\gamma$ and $\gamma+f$ occur with globally nonsquare discriminant. In particular, one quaternion algebra with just $2$ finite ramified places and no real ramification admits failures in every rank $r\ge2$. As $D$ varies over a fixed global field, these counts are unbounded in each such rank.
\end{corollary}
\par}

\begin{proof}
At every ramified real place all the $a_j$ are negative, so the contribution to $b$ is determined by parity. At a ramified finite place choose $r$ nonsquare classes with either square or nonsquare product as desired. For $r=2$ take equal or distinct classes. For $r=3$ take $u,v,uv$ with independent classes $u,v$ or take all $3$ equal. There are at least $4$ local square classes even at dyadic places. Fill the remaining positions in pairs.

At one further finite place $w$ prescribe a nonsquare in the first position and squares elsewhere. Weak approximation realizes these conditions by $a_1,\ldots,a_r$ over $F$. Each $F(\sqrt{a_j})$ embeds in $D$ by the ramification criterion. The images of the square roots are pure quaternions and can be used independently as diagonal entries. This realizes the asserted range. The maximum follows from the count in Theorem~\ref{form:count}, since a globally square discriminant requires $\gamma=0$. Taking exactly $2$ finite ramified places gives $s=2$, $\gamma=0$, hence maximum $2$. The odd representative above also proves failure in this case directly, without the isometry count. Finally one can prescribe arbitrarily many finite ramified places in even number, with no real ones.
\end{proof}

The program \texttt{integral4.py} also checks the quotient by scalar changes and the complement relation in the finite binary spaces above.

\section{Restriction of similarity classes}

What happens to the fiber $\mathcal S_F(h)$ when we extend the ground field? Only the division places at which $\delta$ is a square enter the answer.

{\samepage
\begin{definition}
For a skew-Hermitian form of discriminant $\delta$ put
$$J=\{v\in R_D:\delta\in F_v^{\times2}\},\qquad W(J)=\mathbb F_2^J/\langle\mathbf1\rangle$$
with $W(\emptyset)=0$. If $\delta$ is a global square, then $J=R_D$ has even cardinality. In this case let $W^0(J)$ be the kernel of the sum of coordinates on $W(J)$.
\end{definition}
\par}

Use $W_\delta(J)=W^0(J)$ for a global square and $W_\delta(J)=W(J)$ otherwise. For a finite separable extension $K/F$ let
$$J_K=\{w:w\mid v,\ v\in J,\ [K_w:F_v]\text{ odd}\},\qquad T_K=\{v\in J:\exists\,w\in J_K,\ w\mid v\}$$
Thus $J_K$ consists of places upstairs, while $T_K$ records the places below them.

{\samepage
\begin{theorem}[Restriction]\label{sim:restriction}
With origin $h$ we have $\mathcal S_F(h)\simeq W_\delta(J)$. If $D_K$ remains division, extension of scalars is given by
$$
\begin{aligned}
W_\delta(J)&\longrightarrow W_\delta(J_K)\\
[(u_v)_{v\in J}]&\to[(u_v)_{w\in J_K,\ w\mid v}]
\end{aligned}
$$
where $\delta$ on the right is read over $K$. If $D_K$ splits, the new fiber is trivial. In either case $2$ classes merge exactly when their difference is constant on $T_K$.
\end{theorem}
\par}

\begin{proof}
For a representative $h_c$ of Theorem~\ref{form:count} take the vector
$$u_v(c)=\begin{cases}0&(c,a_1)_v=1\\1&(c,a_1)_v=-1\end{cases}\qquad(v\in J)$$
This records the support of the symbol on $J$. To check independence of choices, pass to the generic splitting field $L$ of $D$. For similar representatives the difference of the Hasse invariants over $L$ is the image of $(\lambda,\delta)$ for some $\lambda\in F^\times$. By Amitsur's theorem~\cite{GS} the supporting Brauer classes $\beta,\beta'$ thus satisfy
$$\beta-\beta'=(\lambda,\delta)+\varepsilon[D],\qquad \varepsilon\in\{0,1\}$$
On $J$ the first term vanishes and the second is constant. Different diagonalizations give the same quadratic form up to isometry for a fixed splitting identification. Changing the identification rescales both quadratic forms by the same scalar, which cancels by Lemma~\ref{v:scale}. If $\delta$ is a global square, local similarity forces the symbol to vanish off $R_D$, so the vector has even sum.

All vectors in $W_\delta(J)$ occur. If $b>0$, complete any vector on $J$ to an even set in $R_D$ by one extra coordinate. If $b=0$, even sets suffice for square discriminant. For nonsquare discriminant an odd set can instead be completed using the extra split place $w$ from the parity construction. In each case realize the symbol with second slot $a_1$ as in that construction. The count in Theorem~\ref{form:count} now proves injectivity.

For a quaternion class $\beta$ the local invariants satisfy
$$\operatorname{inv}_w(\beta_K)=[K_w:F_v]\operatorname{inv}_v(\beta)$$
and their only possible values are $0,1/2$ modulo integers. Thus division places survive precisely over division places of odd local degree. At such places scalar square classes from below are detected, by taking norms. This proves the formula for $J_K$. The representative $h_c$ extends with the same changed entry, so the invariant restricts as asserted. If $\delta$ becomes a square, the even-sum requirement is automatic for the extended representative. If $D_K$ splits, $J_K$ is empty and the similarity principle for quadratic forms applies~\cite{formLUG,Ono}. The criterion follows by quotienting by constant vectors.
\end{proof}

An odd degree extension always retains all the coordinates. Quadratic extensions allow us to choose which ones survive.

{\samepage
\begin{corollary}\label{sim:probes}
Restriction in odd separable degree is injective. For each $B\subset J$ there is a quadratic field extension $K/F$ with $T_K=B$. For a family $(K_i)$ of such extensions form the graph on $J$ with edges
$$v\longleftrightarrow v'\quad\Longleftrightarrow\quad v\ne v',\quad v,v'\in T_{K_i}\text{ for some }i$$
The classes of $x,y$ coincide over every $K_i$ exactly when $x-y$ is constant on each connected component.
\end{corollary}
\par}

\begin{proof}
For odd degree, the sum of the local degrees over each place is odd. For the second assertion choose a scalar locally square at $B$, locally nonsquare at $J-B$, and nonsquare at an auxiliary finite place outside $R_D$. Weak approximation realizes these open conditions. Adjoining the square root gives a field with $2$ local factors at each prescribed square place and one quadratic factor elsewhere on $J$. Apply Theorem~\ref{sim:restriction}. The last assertion is equality of the corresponding binary coordinates along every graph edge.
\end{proof}

If each quadratic test reads only a pair of places, we can count how many tests are needed.

{\samepage
\begin{corollary}\label{sim:minimal}
Suppose only quadratic extensions retaining at most $2$ places of $J$ are used to distinguish the whole fiber jointly. The least possible number is $\dim W_\delta(J)$.
\end{corollary}
\par}

\begin{proof}
An extension retaining $v,v'$ reads just the linear form
$$[x]\to x_v+x_{v'}\in\mathbb F_2$$
and a test retaining fewer places gives no information. Thus at least $\dim W_\delta(J)$ tests are necessary. The pair differences span the dual of $W(J)$ since they separate it. Their restrictions span the dual of any subspace, including $W^0(J)$ when defined. Choose a basis among the restrictions and realize every pair by Corollary~\ref{sim:probes}. This includes zero tests for a singleton fiber.
\end{proof}

In Proposition~\ref{form:two} we have $J=\{3,7\}$. The pair remains distinct over a quadratic extension precisely when both primes split. Indeed $22$ is a square at both primes and is nonsquare over $\mathbb Q$, whereas $-1$ is a nonsquare at both. Thus
$$h\not\sim g\quad\text{over }\mathbb Q(\sqrt{22}),\qquad h\sim g\quad\text{over }\mathbb Q(\sqrt{-1})$$
for the same $2$ forms $h,g$.

The program \texttt{links4.py} tests the binary restrictions by enumerating the possible subsets of retained coordinates and checking the criterion for equality after restriction.

There is a local interpretation of the coordinates in every rank. Write $H$ for the Gram matrix of $h$. A similitude $P^*HP=\lambda H$ is called improper when its reduced norm is $-\lambda^r$. The following calculation gives the local sign criterion of Merkurjev and Tignol~\cite{kmr} and identifies the signs for the representatives $h_c$.

{\samepage
\begin{proposition}[Local orientations]\label{v:orientation}
The set $J$ consists precisely of the places where $h$ has no improper similitude. At a division place $v$, for $H_c=diag(ci_1,i_2,\ldots,i_r)$ we have
$$P^*HP=\lambda H_c\quad\Longrightarrow\quad
\frac{\operatorname{Nrd}(P)}{c\lambda^r}=(c,a_1)_v(\lambda,\delta)_v$$
In particular at $v\in J$ the sign on the left is $(-1)^{u_v(c)}$ for the representatives of Theorem~\ref{sim:restriction}.
\end{proposition}
\par}

\begin{proof}
At a split place take a reflection of the associated quadratic form. At a division place every isometry has reduced norm $1$. Indeed, after splitting, the eigenvalues pair with their inverses with equal multiplicities. The generalized $-1$ eigenspace is defined over $D_v$ as the kernel of a large power of $P+1$, so its dimension in the split representation is even. This proves the assertion about the determinant.

It suffices therefore to compute with one diagonal witness. For a line of square $a_j$ the elements $z,kz$ of Lemma~\ref{v:lines} have reduced norms $N(z),-dN(z)$ and multipliers $N(z),dN(z)$. Thus the reduced norm for a multiplier $\mu$ is $\mu(\mu,a_j)_v$. Taking $\mu=c\lambda$ on the first line and $\mu=\lambda$ on the others proves the formula. With $c=1$ all multipliers occur, and a negative sign occurs exactly when $\delta$ is nonsquare at $v$.
\end{proof}

The proofs for a single form can be summarized by the dependence of the counts and the restriction tests on the local symbols.
\begin{center}
\hypersetup{linkcolor=linkred}
\begin{tikzpicture}[every node/.style={draw,align=center,font=\small,text width=3.15cm,inner sep=5pt},>=Stealth]
\node[dashed] (a) at (0,0) {Local symbols and reciprocity\\\cite{Voight}};
\node[dashed] (b) at (4.35,0) {Isometry count\\\cite{formScharlau}};
\node[dashed] (c) at (8.7,0) {Generic splitting\\\cite{GS}};
\node (d) at (0,-1.9) {\hyperref[form:patch]{Parity test}};
\node (e) at (4.35,-1.9) {\hyperref[form:count]{Fiber size}};
\node (f) at (8.7,-1.9) {\hyperref[sim:restriction]{Restriction}};
\node (g) at (0,-3.6) {\hyperref[form:two]{$2$ division places}};
\node (h) at (8.7,-3.6) {\hyperref[sim:minimal]{Quadratic tests}};
\foreach \x/\y in {a/d,d/e,b/e,c/e,e/f,f/h}\draw[->] (\x)--(\y);
\draw[->] (a.west)--++(-.28,0)|-(g.west);
\end{tikzpicture}
\end{center}
Dashed boxes indicate classical inputs. The rational example only needs local norm calculations, the change of the quadratic Hasse invariant under scaling and reciprocity. The exact count uses the isometry theorem separately. The restriction formula then follows by tracking the same Hilbert symbols over the extension.

\section{Several forms and common multipliers}
\label{sim:multi}

Suppose $g_1,g_2$ are similar to $h_1,h_2$, respectively. We have
$$g_1\simeq x_1h_1,\qquad g_2\simeq x_2h_2$$
with independent changes of basis. Can we take $x_1=x_2$? If $L_i=\{c\in F^\times:ch_i\simeq h_i\}$ are the similarity groups over the common ground field $F$, the question is whether
$$x_1L_1\cap x_2L_2\ne\emptyset,\qquad\text{or equivalently}\qquad \frac{x_1}{x_2}\in L_1L_2$$
Knowing that the cosets meet locally leaves a global problem. More generally we allow $m$ forms and $k$ scalars, with a prescribed monomial in the scalars for each form. Already for binary quadratic forms this includes the norm problems studied by Cortella~\cite{Cort5} and by Bayer-Fluckiger, Lee and Parimala~\cite{BLP5}.

Let $F$ be a global field of characteristic different from $2$. For $1\le i\le m$ fix a finite separable extension $F_i/F$ and a nonsingular form $h_i$ of positive dimension $n_i$ over $F_i$. We use the following data, with $\delta_i$ taken modulo squares in $F_i$.
{\samepage
$$
\begin{array}{|l|c|c|}\hline
h_i & \delta_i & R_i\\ \hline
\text{Quadratic, } n_i \text{ even} & (-1)^{n_i/2}\det h_i & \emptyset\\
\text{Hermitian over } F_i(\sqrt{d_i})/F_i & d_i^{n_i} & \emptyset\\
\text{Skew-Hermitian over } D_i & \prod_{j=1}^{n_i}i_j^2 & R_{D_i}\\ \hline
\end{array}
$$
In the second row the extension is a quadratic field. In the third row $D_i$ is a quaternion division algebra, $i_j$ are the pure diagonal entries of $h_i$ and $R_{D_i}$ is its set of division places as in Section~\ref{q:sim}.
\par}

{\samepage
\begin{definition}[Linked similarities]
Keep the coefficient algebras and ranks fixed. For $k\ge1$ and $M=(m_{ij})\in M_{m\times k}(\mathbb Z)$ set
$$l_i(x)=\prod_{j=1}^k x_j^{m_{ij}},\qquad x\in(F^\times)^k$$
We identify $g=(g_i)$ with $h=(h_i)$ if a single $x$ gives $g_i\simeq l_i(x)h_i$ for every $i$. The fiber $\mathcal S_M(h)$ consists of the global classes satisfying
$$\forall v\ \exists x_v\in(F_v^\times)^k\quad g_{iw}\simeq l_i(x_v)h_{iw}\quad(1\le i\le m,\ w\mid v)$$
where $v$ runs over the places of $F$ and $w$ over those of $F_i$ above $v$.
\end{definition}
\par}

Only $M$ modulo $2$ matters, since square factors can be absorbed into the bases. The case $k=1$ with $m_{i1}=1$ for every $i$ gives one common scalar. The division places can obstruct such a choice even when every individual similarity problem has a positive answer.

Write $[x,d]_w\in\mathbb F_2$ for the additive Hilbert symbol, equal to $1$ in the nonsplit case. At $w\mid v$ put
$$j_{iw}(x_v)=[l_i(x_v),\delta_i]_w$$
At a real $w$ we also record the signature for quadratic forms, for the quadratic forms obtained by splitting $D_i$ and for Hermitian forms over $\mathbb C/\mathbb R$. Use the same splitting for both forms being compared.

Call $w$ \emph{unbalanced} for $i$ if the positive and negative indices of $h_i$ differ. A scalar preserves such a signature exactly when positive. A division quaternion place imposes no sign condition, nor does a split quadratic \'etale algebra in the unitary case.

{\samepage
\begin{lemma}\label{sim:beta}
For $g$ locally equivalent to $h$, each component has a difference invariant
$$\beta_i(g,h)\in\left\{b\in\bigoplus_w\mathbb F_2:\sum_w b_w=0\right\}\big/\langle\mathbf1_{R_i}\rangle$$
with $w$ running over the places of $F_i$. For every choice of local multipliers we have $\beta_{iw}(g,h)=j_{iw}(x_v)$ off $R_i$. The invariant is additive on triples and rescaling $g_i$ by $z\in F_i^\times$ adds $([z,\delta_i]_w)_w$. Global componentwise isometry is equivalent to vanishing of the invariants and equality of the real signatures.
\end{lemma}
\par}

\begin{proof}
For quadratic forms the determinant classes agree locally everywhere, hence globally. Use the difference of the Hasse invariants. The assertions follow from the scaling formula and Hasse-Minkowski.

For Hermitian forms use
$$\beta_{iw}(g,h)=\left[\frac{\det g_i}{\det h_i},d_i\right]_w$$
Indeed the passage to the underlying quadratic form is
$$\langle a_1,\ldots,a_{n_i}\rangle\ \to\ \mathop{\perp}_j a_j\langle1,-d_i\rangle$$
Its Hasse difference is the symbol above, and the real signatures over $\mathbb C/\mathbb R$ double. Rescaling multiplies the determinant by $z^{n_i}$, giving the symbol with $\delta_i=d_i^{n_i}$.

By Jacobson's theorem~\cite{Jac}, isometry of the underlying quadratic forms implies Hermitian isometry. Here is the argument. Choose a common nonzero represented value, split off the corresponding Hermitian line on both sides and cancel the underlying binary quadratic spaces. Induction proves the claim locally and globally. In the split \'etale case the form is a perfect pairing of the $2$ summands.

For quaternionic forms compare the Hasse invariants over the generic splitting field of $D_i$. By Theorem~\ref{form:count}, $g_i$ is isometric to a scalar multiple of a modification of one diagonal entry. After reordering, the Hasse difference comes from the Brauer class
$$(c,i_1^2)+(z,\delta_i)\qquad\text{for}\qquad g_i\simeq z\langle ci_1,i_2,\ldots,i_{n_i}\rangle$$
over $F_i$. By Amitsur's theorem~\cite{GS} the ambiguity is exactly addition of $[D_i]$, giving the row $\mathbf1_{R_i}$. This proves additivity, the local formula and the scaling rule.

If the invariant vanishes and the real signatures agree, the forms are locally isometric, including at the division places where every scalar acts trivially on isometry classes. The completeness argument of Theorem~\ref{form:count} gives global isometry. In all $3$ cases reciprocity gives even sum.
\end{proof}

We reduce the infinitely many local choices to a finite calculation. Let $P$ be the normal closure over $F$ of the compositum of the $F_i(\sqrt{\delta_i})$, taking just $F_i$ when $\delta_i$ is square. Choose a nonempty finite set $T$ of places of $F$ containing the archimedean and dyadic places, those below the $R_i$ and all places ramified in $P$. Put
$$L=\{d\in F^\times/F^{\times2}: v(d)=0\ (2)\ \text{for all }v\notin T\}$$
For $d\in L$ each exponent of the divisor outside $T$ is even. Writing $\mathcal O_T$ for the ring of $T$-integers, we obtain the map
$$L\longrightarrow Cl(\mathcal O_T)[2],\qquad d\to\left[\sum_{v\notin T}\frac{v(d)}{2}\,v\right]$$
Changing the representative of $d$ by a square adds a principal divisor. The class vanishes exactly when we can divide $d$ by a square to obtain a $T$-unit. Thus both the kernel $\mathcal O_T^\times/\mathcal O_T^{\times2}$ and the image are finite, by the $T$-unit theorem and finiteness of the class group.

Use $2$ spaces, one for the multipliers and one for the division places,
$$H=Hom(L,\mathbb F_2)^k,\qquad B=\bigoplus_i\mathbb F_2^{R_i}$$
The classes $N_{F_i/F}\delta_i$ belong to $L$ since all local square classes involved are unramified off $T$.

For $x_v\in(F_v^\times)^k$ and $p\in H$ define $e_v(x_v)\in H$ and $Ap\in\mathbb F_2^m$ by
$$e_v(x_v)_j(d)=[x_{v,j},d]_v,\qquad (Ap)_i=\sum_j m_{ij}p_j(N_{F_i/F}\delta_i)$$
The projection formula for Hilbert symbols gives
$$(Ae_v(x_v))_i=\sum_{w\mid v}j_{iw}(x_v)$$
Indeed corestriction of $(l_i(x_v),\delta_i)$ takes the norm in the second slot and adds the local invariants~\cite{Voight}.

{\samepage
\begin{definition}
Let $Z$ be the space of pairs satisfying the row equations
$$Z=\left\{(p,b)\in H\oplus B:(Ap)_i=\sum_{w\in R_i}b_{iw}\ \text{for all }i\right\}$$
Let $U\subset Z$ be generated by $(0,\mathbf1_{R_i})$ in each quaternionic row and by the local vectors
$$\big(e_v(t),\ (j_{iw}(t))_{w\in R_i,\ w\mid v}\big),\qquad t\in(F_v^\times)^k$$
extended by zeros at the other division places. Here $v$ is arbitrary and we require $j_{iw}(t)=0$ for all $w\mid v$ outside $R_i$ and $l_i(t)>0$ at every unbalanced real $w\mid v$ for $i$.
\end{definition}
\par}

The generators lie in $Z$ by the projection formula and evenness of each $R_i$. At $T$ enumerate local square classes. Outside $T$ the maps depend only on the valuation parities of $t$ and the Frobenius conjugacy class in $P F(\sqrt L)/F$. Indeed the cycles of a Frobenius element on the embeddings of $F_i$ give the places $w$. Raising this element to the cycle length tests splitting of $\sqrt{\delta_i}$ there. A uniformizer of $F_v$ remains a uniformizer at $w$. All conjugacy classes occur off $T$ by Chebotarev~\cite{Neukirch,Rosen}, using Dirichlet density also for function fields.

{\samepage
\begin{lemma}\label{sim:idele}
Let $x$ be an idele of $F$. If $\sum_v[x_v,d]_v=0$ for every $d\in L$, there exists $z\in F^\times$ with
$$x_v/z\in F_v^{\times2}\quad(v\in T),\qquad v(x_v/z)=0\ (2)\quad(v\notin T)$$
Thus one scalar realizes the local square classes at $T$ and the valuation parities elsewhere.
\end{lemma}
\par}

\begin{proof}
Divide the idele group by principal ideles, local squares at $T$ and units times squares elsewhere. The quotient is an elementary abelian $2$-group, discrete since the local subgroup is open. By global class field theory~\cite{Tate} and Kummer theory its characters are precisely
$$x\to\sum_v[x_v,d]_v,\qquad d\in L$$
Indeed these correspond to the quadratic extensions unramified outside $T$ and the trivial character. At a nondyadic place a square class gives an unramified or trivial extension exactly when its valuation is even. The characters separate points, so $x$ represents zero in the quotient. No norm principle for a noncyclic extension is required.
\end{proof}

The idele criterion identifies the passage from local to global multipliers with a quotient of the finite space $Z$.

{\samepage
\begin{theorem}[Linked similarities]\label{sim:linked}
There is a pointed bijection
$$\mathcal S_M(h)\simeq Z/U,\qquad \#\mathcal S_M(h)=2^{\dim Z-\dim U}$$
The number depends only on the ranks, discriminants, division sets, fields, unbalanced real places and multiplier matrix. It is independent of $T$.
\end{theorem}
\par}

\begin{proof}
Choose representatives of the $\beta_i(g,h)$ and local multipliers $x_v$. By Lemma~\ref{sim:beta} and the local classifications in its proof we can take $x_v=1$ almost everywhere. Associate to $g$ the pair
$$p=\sum_v e_v(x_v),\qquad b_{iw}=\beta_{iw}(g,h)+j_{iw}(x_v)\quad(w\in R_i)$$
Since $\beta_{iw}=j_{iw}(x_v)$ off $R_i$, evenness of $\beta_i$ gives
$$\sum_{w\in R_i}b_{iw}=\sum_v\sum_{w\mid v}j_{iw}(x_v)=(Ap)_i$$
by the projection formula. Thus $(p,b)\in Z$.

Changing the representatives adds row indicators. Changing a local multiplier adds the corresponding local generator of $U$. Conversely both operations are allowed, since the local generators preserve all symbols off the division places and all required signs. A global rescaling leaves $p$ unchanged by reciprocity and leaves $b$ unchanged modulo row indicators by the scaling formula. The class of $h$ maps to zero.

To prove injectivity, take the difference for $2$ members of the fiber. Their unbalanced places agree, their local multipliers divide and their invariants subtract. If the difference vanishes modulo $U$, adjust the representatives and the multipliers to get $p=b=0$. Apply Lemma~\ref{sim:idele} in each coordinate to get $z=(z_j)\in(F^\times)^k$. At $T$ we have the prescribed square classes. Elsewhere the discrepancies have even valuation and pair trivially with the unramified $\delta_i$ over $F_{iw}$. Hence
$$\beta_{iw}=j_{iw}(x_v)=j_{iw}(z)\qquad\text{for every }i,w$$
including division places since $b=0$. The signs also agree, so Lemma~\ref{sim:beta} gives global equivalence.

For surjectivity take $(p,b)\in Z$. By Kummer theory and Chebotarev, for each nonzero $p_j$ choose a distinct finite place $v_j\notin T$ with Frobenius element $p_j$ in $F(\sqrt L)/F$. Take $x_{v,j}$ to be a uniformizer at $v_j$ and $1$ elsewhere, using $1$ throughout for $p_j=0$. Then $\sum_v e_v(x_v)=p$. Prescribe
$$\beta_{iw}=\begin{cases}
j_{iw}(x_v)&w\notin R_i\\
b_{iw}&w\in R_i
\end{cases}$$
The row equations give even sum since $x_v=1$ at $T$. We realize each row, keeping the real signatures unchanged. For empty support we keep the original form.

For a quadratic form choose at each place in the support a binary subform of nonsquare signed discriminant. In dimension $2$ this follows from $j_{iw}\ne0$. In higher even dimension a diagonal pair suffices unless all such pairs are hyperbolic. In that case take a line of value $1$ from one hyperbolic plane and a line of value $-u$ from another, with $u$ nonsquare.

Approximate the $2$ basis vectors simultaneously over $F_i$. This gives a global binary summand whose signed discriminant $a$ is nonsquare at every required place. By Section~\ref{q:sim} choose $c$ positive at all real places with
$$\operatorname{supp}(c,a)=\{w:\beta_{iw}=1\}$$
Multiplying just this summand by $c$ changes the Hasse invariant by the required symbol.

For a Hermitian form multiply one entry by a totally positive $c$ with $(c,d_i)$ supported on the required set. Such a choice is possible since $j_{iw}\ne0$ requires $d_i$ nonsquare.

For a quaternionic form diagonalize and assign each split place in the support to an entry $i_j$ with $i_j^2$ nonsquare there. Such an entry exists since $j_{iw}\ne0$ forces $\delta_i$ nonsquare. Assign the division places in the support to the first entry. If $S_j$ denotes the set assigned to $i_j$, fix one division place $w_0$ and put
$$S'_j=\begin{cases}
S_j&\#S_j\ \text{even}\\
S_j\mathbin{\triangle}\{w_0\}&\#S_j\ \text{odd}
\end{cases}$$
An even number of sets change, so the sum of their indicators is unchanged modulo $2$. Every $i_j^2$ is nonsquare at $w_0$.

Choose $c_j$ positive at all split real places with $\operatorname{supp}(c_j,i_j^2)=S'_j$. Replace $i_j$ by $c_j i_j$. Over the generic splitting field the Hasse differences add by the scaling formula. At division places the rescalings are isometries. In all $3$ cases the local classification in Lemma~\ref{sim:beta} gives the required local multipliers, and the resulting family maps to $(p,b)$.
\end{proof}

For a common scalar the equations come directly from relations among the discriminants.

{\samepage
\begin{corollary}[One common scalar over the same field]\label{sim:same}
Suppose $F_i=F$ and $l_i(x)=x$ for every $i$, with $k=1$. Put $V=\langle\delta_i\rangle\subset F^\times/F^{\times2}$. Retain the vectors $b\in B$ satisfying
$$\prod_i\delta_i^{a_i}=1\ \text{modulo squares}\quad\Longrightarrow\quad\sum_i a_i\sum_{v\in R_i}b_{iv}=0$$
for all $a\in\mathbb F_2^m$. The fiber is this space modulo the row indicators and the division-place parts of the local shifts in $U$. In particular any list of even-dimensional quadratic and quadratic-extension Hermitian forms over $F$ satisfies the Hasse principle for a common multiplier.
\end{corollary}
\par}

\begin{proof}
The row sums must be the values of a linear functional on the $\delta_i$. Every functional on $V$ extends to $L$, so projection $Z\to B$ has the stated image. Its kernel is
$$\{(p,0):p|_V=0\}$$
For such a $p$ choose a place outside $T$ with Frobenius element $p$ in $F(\sqrt L)/F$. All the $\delta_i$ split there, so a uniformizer gives $(p,0)\in U$. This proves the quotient formula. In the last case $B=0$.
\end{proof}

Quaternion lines illustrate what the division places contribute even in rank $1$.

{\samepage
\begin{example}[A shared scalar for quaternion lines]\label{sim:lines}
Over $\mathbb Q$ choose pure quaternions $i_j\in D_j$ with $i_j^2=2$. The odd prime formula and reciprocity give
$$
\begin{array}{|c|c|c|c|c|}\hline
D_j & R_{D_j} & h_j & g_j=c_j h_j & \operatorname{supp}(c_j,2)\\ \hline
(2,3) & \{2,3\} & \langle i_1\rangle & \langle39i_1\rangle & \{3,13\}\\
(2,55) & \{5,11\} & \langle i_2\rangle & \langle65i_2\rangle & \{5,13\}\\ \hline
\end{array}
$$
A common multiplier is $1$ locally except at $13$, where $13$ works. Since at least one algebra splits at every place, a global common multiplier $x$ would force $\operatorname{supp}(x,2)=\{13\}$, contradicting reciprocity. In Corollary~\ref{sim:same} the $2$ row sums must agree and all local shifts on the division coordinates vanish. Modulo the $2$ rows the dimension is $4-1-2=1$. Thus these $2$ classes exhaust the fiber, although each individual fiber is a singleton.
\end{example}
\par}

The program \texttt{arithmetic5.py} checks the $4$ supports in this example. It also compares dimensions computed from the full local data with those from the finite quotient of Theorem~\ref{sim:linked} on a family of binary tables.

{\samepage
\begin{corollary}[Change of the base field]\label{sim:linkedodd}
For a finite separable extension $K/F$ repeat row $i$ of $M$ on each field factor of $F_i\otimes_F K$. Use the Morita quadratic form on a split quaternion component and omit a split unitary component. Extend the local witnesses diagonally and replace each coordinate $\beta_{iw}$ by
$$[E_u:F_{iw}]\beta_{iw}\qquad(u\mid w)$$
on the field factor $E$ at $u$. These rules compute restriction by Theorem~\ref{sim:linked}. For odd $[K:F]$ restriction is injective on each fiber.
\end{corollary}
\par}

\begin{proof}
The coordinate rule follows by restriction of quaternion symbols. For the generic splitting description in Lemma~\ref{sim:beta} use a one-entry modification and its scalar. The symbol vanishes on split unitary components. The complement ambiguity restricts to the quaternion class on each new factor, hence is allowed. Recompute $p$ using the extended witnesses and square classes.

Suppose $2$ members become equivalent with multipliers $x\in(K^\times)^k$. Set $z_j=N_{K/F}x_j$. Over each factor $E$ of $F_i\otimes_F K$ the restricted difference $\beta_i$ is the symbol of $l_i(x)$ and $\delta_i$, up to the restricted quaternion class when present. Corestrict and sum over $E$. In the Brauer group of $F_i$ we obtain
$$[K:F]\beta_i=\sum_E\operatorname{Cor}_{E/F_i}(l_i(x),\delta_i)=(l_i(z),\delta_i)$$
modulo $[D_i]$ in the quaternionic case. Indeed corestriction after restriction multiplies by the degree, and the product of the factor norms of a scalar from $K$ is its norm to $F$.

If $[K:F]$ is odd, at each unbalanced real place there are an odd number of real factors, all requiring the same multiplier sign. Complex factors contribute positive norm. Thus $z$ also gives the correct signatures. Since $[K:F]\beta_i=\beta_i$, Lemma~\ref{sim:beta} proves equivalence over $F$.
\end{proof}

Odd-dimensional quadratic components over $F$ itself may be added to Theorem~\ref{sim:linked}. For these rows we must have
$$l_i(x)=\frac{\det g_i}{\det h_i}\qquad\text{in }F^\times/F^{\times2}$$
All binary relations among the rows hold for the ratios by local solvability and detection of global squares. Make a change of coordinates by an invertible binary matrix so that a basis of these rows gives the first coordinate functions. A global rescaling then normalizes all the ratios to $1$.

The corresponding coordinates must now be squares locally and globally, so they have no effect on any form. The odd components become isometric by Hasse-Minkowski. Delete them and the forced coordinates and apply the theorem to the remaining matrix, with a dummy zero column if necessary. Thus one odd-dimensional quadratic component reduces the common-scalar problem to isometry.

For a norm interpretation take $F_i=F$, $h_i=\langle1,-d_i\rangle$ for $3$ nonsquare classes and $E_i=F(\sqrt{d_i})$. With multiplier rows $(1,0),(0,1),(1,1)$ the test becomes
$$(h_1,h_2,ch_3)\sim_M(h_1,h_2,h_3)\quad\Longleftrightarrow\quad c\in\prod_{i=1}^3 N_{E_i/F}(E_i^\times)$$
where $\sim_M$ denotes linked similarity. Indeed the multiplier group of each binary form is the corresponding norm group. This recovers the $3$-factor problem of~\cite{BLP5}. For arbitrary $F_1/F$, one binary form over $F_1$ with a multiplier from $F$ gives the relative norm quotient in~\cite{Cort5}. Theorem~\ref{sim:linked} treats these norm conditions and the division-place coordinates together.

\section{Affine groups of multipliers}

In Section~\ref{sim:multi} we chose $x_1,\ldots,x_k$ freely. What if a scalar has to be a norm? More generally, we can ask that all the scalars come from a single point of an algebraic group.

Keep $h_i$ over $F_i$, the data $\delta_i,R_i$ and the convention on real signatures.

{\samepage
\begin{definition}
Let $J$ be an affine group scheme of finite type over $F$, with homomorphisms
$$\lambda_i:J\to\operatorname{Res}_{F_i/F}\mathbb G_m\qquad(1\le i\le m)$$
For each place $v$ of $F$ we require a single $x_v\in J(F_v)$ such that
$$g_{iw}\simeq\lambda_i(x_v)_w h_{iw}\qquad(1\le i\le m,\ w\mid v)$$
We denote by $\mathcal S_J(h)$ the families satisfying these conditions modulo independent changes of basis and simultaneous rescaling by $(\lambda_i(x))_i$ with $x\in J(F)$.
\end{definition}
\par}

This replaces the monomials defining $\mathcal S_M(h)$ by the $\lambda_i$. We require neither surjectivity of these maps nor connectedness of $J$.

For $x\in J(F_v)$ record the symbols and signs
$$j_{iw}(x)=[\lambda_i(x)_w,\delta_i]_w,\qquad (-1)^{s_{iw}(x)}=\operatorname{sign}(\lambda_i(x)_w)$$
using the first coordinate at every $w\mid v$ and the second only at unbalanced real places. Write $j$ for the combined homomorphism on adeles. The $2$ spaces of records are
$$V=j(J(\mathbb A_F)),\qquad P=j(J(F))\subset V$$
Their elements have finite support. Indeed the images are units almost everywhere, and symbols of $2$ units vanish in odd residue characteristic.

The projection $\pi$ deletes the symbols at $w\in R_i$ and keeps every sign. We identify the deleted coordinates with $B=\bigoplus_i\mathbb F_2^{R_i}$. Put
$$
\begin{aligned}
Y&=\left\{y\in\pi V:\sum_w y_{iw}=0\ \text{whenever }R_i=\emptyset\right\}\\
B^0&=\left\{b\in B:\sum_{w\in R_i}b_{iw}=0\ \text{for all }i\right\},\qquad
C=\langle\mathbf1_{R_i}:1\le i\le m\rangle
\end{aligned}
$$
where $y_{iw}$ denotes the symbol coordinate. Reciprocity gives $\pi P\subset Y$ and $P\cap\ker\pi\subset B^0$.

{\samepage
\begin{theorem}[$2$ obstructions]\label{sim:affine}
With base point $h$ the fiber is a finite binary vector space fitting into an exact sequence
$$0\to B^0/(C+(P\cap\ker\pi))\to\mathcal S_J(h)\to Y/\pi P\to0$$
The right term tests for a global multiplier up to local isometry. The left term measures the remaining obstruction to global isometry modulo allowed rescalings. For commutative $J$, restriction is injective under every finite separable extension of odd degree.
\end{theorem}
\par}

\begin{proof}
Before dividing by the row indicators in Lemma~\ref{sim:beta}, a family gives a record $r$ of changes in signatures and symbols. The symbols have even sum in every row. Local equivalence puts $\pi r$ in $Y$, since one can take identity witnesses almost everywhere and assemble the other witnesses into an adele.

Conversely, take such a record with $\pi r\in Y$ and choose local witnesses for its projection. At real division places both signs preserve local isometry. A Hilbert symbol there may distinguish the signs, even though neither sign gives a local isometry obstruction.

First choose $z_i\in F_i^\times$ independently by weak approximation to match all unbalanced signs. Replace the requested symbols by
$$r'_{iw}=r_{iw}-[z_i,\delta_i]_w,\qquad \sum_w r'_{iw}=0$$
by reciprocity. At split and unitary real places the requested signatures now agree with those of $h_i$. A balanced real form is isometric to its negative, so its local scaling symbols also vanish.

Off $R_i$ the new symbols are those of $\lambda_i(x_v)_w/z_i$. We can therefore use the $3$ constructions in the proof of Theorem~\ref{sim:linked}. Rescale a binary summand in the quadratic case, a diagonal entry in the Hermitian case and the indicated pure quaternion entries in the remaining case. These constructions use only evenness, the available nonsquare classes and unchanged signatures. They realize $r'$ with any prescribed division coordinates of the required parity. Multiply back by $z_i$ to recover $r$. The $z_i$ need not come from $J$ since this step only constructs forms.

Thus the space of records is
$$W_0=\left\{r\in V+B:\sum_w r_{iw}=0\ \text{for every }i\right\}$$
where we sum only symbols. Each row with $R_i\ne\emptyset$ can be completed to even sum at a division place. Hence $\pi W_0=Y$ and $W_0\cap\ker\pi=B^0$. By Lemma~\ref{sim:beta} the equivalence relation is translation by $C+P$. Applying $\pi$ to $W_0/(C+P)$ gives the asserted sequence.

To prove finiteness, omit a nonempty finite set of places containing the archimedean places and those of bad reduction. On the remaining restricted product the kernel of $j$ contains a compact open subgroup obtained from integral points almost everywhere. Finiteness of class numbers for affine groups \cite{Borel,classFF} gives finitely many records there modulo the projected rational records. The omitted local record spaces are finite too. Thus $V/P$ and its subquotient $Y/\pi P$ are finite. This argument need not give effective representatives.

For commutative $J$ and a finite separable extension $K/F$, put
$$N_{K/F}(x)=\prod_{\tau:K\hookrightarrow F^{sep}}\tau(x)\qquad(x\in J(K))$$
with embeddings over $F$. The product is independent of the order and fixed by Galois, so it belongs to $J(F)$ by descent of points. This requires neither connectedness nor smoothness. Each $\lambda_i$ carries the product to the norm on the target, including all factors of $F_i\otimes_F K$.

If $x$ gives an equivalence over $K$, the symbol of the norm is the sum of the corestrictions as in Corollary~\ref{sim:linkedodd}. The quaternion ambiguities map into $C$. For odd $[K:F]$ the number of real factors above an unbalanced place is odd, giving the required sign. Since $[K:F]$ acts as the identity on the binary differences, Lemma~\ref{sim:beta} gives equivalence over $F$.
\end{proof}

Over a number field we can also describe the fiber by Galois cohomology. For an algebraic group $L$ define its Tate-Shafarevich set
$$\mathrm{Sha}^1(F,L)=\ker\left(H^1(F,L)\to\prod_v H^1(F_v,L)\right)$$
with the trivial torsor as base point. Let $U$ be the product of the groups of changes of basis over the coefficient algebras, viewed over $F$ by restriction of scalars. Let $H_h$ consist of the pairs $(x,P)\in J\times U$ with $P_i^*h_iP_i=\lambda_i(x)h_i$ for all $i$. Then
$$\mathcal S_J(h)\simeq\ker\left(\mathrm{Sha}^1(F,H_h)\to\mathrm{Sha}^1(F,J)\right)$$
Indeed, a family $g$ in the local class determines the torsor of changes from $h$ to $g$, trivial at every completion. Conversely a cocycle in $H_h$ trivial in $J\times U$ is the coboundary of a change of basis and multipliers over $\bar F$. Transporting $h$ by this change gives an $F$-rational family, unique up to the rational action. Local triviality is exactly local equivalence. Hilbert $90$ for the general linear groups, including the quaternionic ones, removes $U$ from the target.

For the split tori of Section~\ref{sim:multi} and for induced tori the target is trivial. For connected reductive groups the work of Sansuc~\cite{San}, Kottwitz~\cite{Kott22,Ko} and Borovoi~\cite{Bo} gives a finite abelian group description of $\mathrm{Sha}^1$. Here an orthogonal factor can make $H_h$ disconnected. The symbol calculation in Theorem~\ref{sim:affine} also explains why every class has order dividing $2$.

For induced tori the embedding coordinates of the source fields give a direct computation of both terms.

{\samepage
\begin{corollary}[An explicit test for induced tori]\label{sim:induced}
Suppose
$$J=\prod_j\operatorname{Res}_{E_j/F}\mathbb G_m$$
with $E_j/F$ finite separable. For any multiplier maps $\lambda_i$, the fiber and the $2$ obstructions are computable by finite matrices over $\mathbb F_2$.
\end{corollary}
\par}

\begin{proof}
Over a common normal closure the $\lambda_i$ are Galois equivariant integer matrices on embedding coordinates. Enlarge $T$ of Section~\ref{sim:multi} to include all ramification in the normal closure of the $E_j$ and $F_i(\sqrt{\delta_i})$. For each $E_j$ take the space $L_j$ of square classes with even valuation outside the places above $T$. Replace $H$ by
$$H=\bigoplus_j Hom(L_j,\mathbb F_2)$$
and for $t\in J(F_v)$ use the rules
$$e_v(t)_j(d)=\sum_{u\mid v}[t_{ju},d]_u,\qquad (A e_v(t))_i=\sum_{w\mid v}j_{iw}(t)$$
where $u$ runs over places of $E_j$ and $w$ over places of $F_i$.

To check that $A$ is defined on all of $H$, write $e(t)=\sum_v e_v(t_v)$ for an idele of $J$. Every functional occurs, by using Kummer theory and one uniformizer for each nonzero component at a prime of $E_j$ of prescribed Frobenius element in $E_j(\sqrt{L_j})$.

If $e(t)=0$, apply Lemma~\ref{sim:idele} in each $E_j$. After dividing by rational elements the inputs are squares above $T$ and have even valuations elsewhere. The same holds for the outputs, by integrality of the embedding matrices and absence of ramification off $T$. Thus all symbols and signs of the corrected inputs vanish. The removed rational outputs have zero total symbols by reciprocity. This proves independence of the lifts.

With these maps form $Z,U$ as in Section~\ref{sim:multi}. The idele argument gives injectivity in the proof of Theorem~\ref{sim:linked}. For surjectivity lift $p$ to any idele $t$ and prescribe
$$\beta_{iw}=b_{iw}+j_{iw}(t_v)\qquad(w\in R_i,\ w\mid v)$$
at the division places. The realization in Theorem~\ref{sim:affine} applies to the completed rows. This gives the quotient $Z/U$.

At $T$ compute the maps on local square classes. Away from $T$ take the compositum of the normal closures above and those of $E_j(\sqrt{L_j})$. The latter are unramified there by the even valuations and the exclusion of dyadic places. For each conjugacy class of Frobenius elements, use every binary valuation vector constant on the source cycles. Applying the embedding matrices modulo $2$ gives vectors constant on target cycles. These are precisely the output valuation parities since the ramification indices are $1$. On either side a cycle of length $a$ uses the $a$th power of the chosen Frobenius element to test the relevant square root. This gives both $e_v$ and the target symbols. Chebotarev supplies every class.
\end{proof}

Even a single binary form leads to a product of norm groups.

{\samepage
\begin{example}[Products of norms]
Take $h=\langle1,-d\rangle$ for a nonsquare $d\in F^\times$ and use the multiplier $\prod_j N_{E_j/F}(x_j)$. Write $K=F(\sqrt d)$ and
$$U=N_{K/F}K^\times\prod_jN_{E_j/F}E_j^\times$$
with $U_v$ the analogous product of local norm groups, including all factors above $v$. Then
$$\mathcal S_J(h)\simeq\ker\left(F^\times/U\to\prod_v F_v^\times/U_v\right)$$
since diagonalization writes any binary form of the same signed discriminant as a scalar multiple of $h$, whose isometric scaling group is $N_{K/F}K^\times$. This is the case of a cyclic factor studied by Bayer-Fluckiger, Lee and Parimala~\cite{BLP5}. Corollary~\ref{sim:induced} computes the kernel for arbitrary separable degrees of the other factors.
\end{example}
\par}

For the multinorm principle under disjointness hypotheses see Pollio and Rapinchuk~\cite{PR}, and for its relation with weak approximation see Demarche and Wei~\cite{DW}.

For a general multiplier group, finiteness of the adelic class set alone does not give the relations between the records. The key is that outside a finite set only valuations of characters enter the calculation.

Assume $F$ is a number field, or a global function field of odd characteristic with $J$ smooth and the smooth unipotent radical of its identity component split with reductive quotient. Use exact global field arithmetic, including ideal class and unit groups, and the usual local field operations. We give no complexity bound.

Divide out the indicated normal unipotent subgroup. Its characters vanish, and its torsors have points by a split filtration and additive Hilbert $90$. Thus the character images on local and global points are unchanged. In characteristic $0$ smoothness and the radical conditions hold automatically.

Let $G$ be the resulting reductive identity component. Take a $z$-extension
$$1\to Q\to H\to G\to1,\qquad D=H^{der},\qquad T_0=H/D$$
where $Q$ is a central induced torus and $D$ is simply connected semisimple. Indeed, map the product of the simply connected cover of $G^{der}$ and the central radical torus onto $G$ by multiplication. Embed the finite central kernel in an induced torus by surjecting a permutation lattice onto its character module. Push out by this embedding. The simply connected factor still embeds since the map on the kernel is injective, giving the usual construction \cite{CT22,Kott22}. Use this extension, component representatives over a separable closure with their Galois action, splitting fields and character maps as input.

{\samepage
\begin{lemma}\label{sim:liftpoints}
The map $H\to G$ is surjective on local and global points. The multipliers on $H$ factor through $T_0$, and the rational points of $T_0$ lifting to $H$ are exactly
$$\{t\in T_0(F):t_v\in\operatorname{im}(H(F_v)\to T_0(F_v))\text{ for every real }v\}$$
where each real image contains the identity component.
\end{lemma}
\par}

\begin{proof}
Use Hilbert $90$ for $Q$ and triviality of characters on $D$. The fiber over $t$ is a $D$-torsor. At nonreal places it has a point by the local theorem for $D$. The Hasse principle for simply connected semisimple groups gives the assertion over $F$. For both results see Poonen~\cite{Poonen22}. At real places smoothness gives an open subgroup, which contains the identity component.
\end{proof}

Write $f:H\to T_0$ for the quotient and $u=f|_Q$. Choose a finite Galois extension $K/F$ containing the $F_i$, splitting $Q,T_0$ and defining all component representatives. If $y$ represents a component and $\sigma$ stabilizes it, then $a_\sigma=y^{-1}\sigma(y)\in G(K)$. By Hilbert $90$ choose a lift $b_\sigma\in H(K)$ for each such value. For the valuation calculations put
$$\Delta=Gal(K/F),\qquad M=X_*(T_0)$$
For each cyclic subgroup $C'\subset\Delta$, including the trivial subgroup, choose a basis of $M^{C'}$. For every basis vector $\nu$ use the field $K^{C'}$ and form
$$\rho:I=\prod_{C',\nu}\operatorname{Res}_{K^{C'}/F}\mathbb G_m\to T_0$$
by multiplying the conjugates of $\nu$ on the embedding coordinates. Write $j_I$ for the records of the resulting multiplier maps.

At an unramified place with decomposition group $C'$, valuations of a local torus point lie in $M^{C'}$. The distinguished place of $K^{C'}$ has local degree $1$, so a uniformizer in the factor indexed by $\nu$ supplies that valuation vector. This also works over any larger finite Galois splitting field with its corresponding induced torus.

{\samepage
\begin{lemma}\label{sim:compdata}
Under the stated hypotheses one can determine which components after unipotent reduction have rational points and find representatives for them. At any completion one can decide local solubility and compute the local records.
\end{lemma}
\par}

\begin{proof}
Only components fixed by the relevant Galois group can have points. For such a component use its representative $y$ and the lifts $b_\sigma$ above. Work first over $F$ with group $\Delta$, or at a finite place over $F_v$ with a chosen completion $K_w$ and decomposition group $\Gamma$. In the local case only $\Gamma$ needs to fix the component.

The defect of the lifts belongs to $Q$. We solve for a cochain $z$ in $Q$ and a point $t$ of $T_0$ simultaneously, over $K$ or $K_w$, by the equations
$$
\begin{aligned}
z_\sigma\,\sigma(z_\tau)z_{\sigma\tau}^{-1}&=q_{\sigma,\tau},
& q_{\sigma,\tau}&=b_\sigma\,\sigma(b_\tau)b_{\sigma\tau}^{-1}\\
u(z_\sigma)t^{-1}\sigma(t)&=f(b_\sigma)
\end{aligned}
$$
for all group elements $\sigma,\tau$. These are monomial equations on split tori with Galois action.

To see necessity, a rational point makes $a_\sigma=g^{-1}\sigma(g)$ for some $g$ in $G$ over the splitting field. Lift $g$ to $h\in H$ and take $z_\sigma=b_\sigma(h^{-1}\sigma(h))^{-1}$ and $t=f(h)$. Conversely $z_\sigma^{-1}b_\sigma$ is an $H$-cocycle by centrality of $Q$. Its torsor maps to the given component with fibers under $Q$. The second equation trivializes its projection to a $T_0$-torsor. Over a point of the latter the fiber is a $D$-torsor. At a finite place it has a point by the local theorem used in Lemma~\ref{sim:liftpoints}.

Globally we also require a point of the original component at every real place. These tests are effective by real quantifier elimination. Each such point lifts to the $H$-torsor by Hilbert $90$. We claim that we can move the rational point of the projected torsor to the connected components of these real projections. Indeed
$$T_0(F)\to\prod_{v\ {\rm real}}\pi_0(T_0(F_v))$$
is onto. By the classification of real tori each component is represented by $\nu(-1)$ for an invariant cocharacter $\nu$. For a real decomposition group $C'$ the distinguished embedding of $K^{C'}$ is real. Use the basis of $M^{C'}$ in the definition of $I$ and prescribe signs independently there and at all other real embeddings by weak approximation. This gives the claim. The real identity components lift by Lemma~\ref{sim:liftpoints}, so the remaining $D$-torsor is everywhere locally trivial. The Hasse principle gives a rational point. Once existence is known, enumeration in the global field finds a representative.

We now give the finite tests for the equations. For $r\in Q$ over the splitting field we may replace the unknowns by
$$z'_\sigma=z_\sigma(r^{-1}\sigma(r))^{-1},\qquad t'=t\,u(r)$$
without changing either right hand side. We use this freedom to bound the valuations of $z$ first.

Globally take a nonempty finite set $S$ containing the archimedean places, the ramified places and the supports of $q$ and $f(b)$ in split coordinates. Enlarge $S$ until the rings of $S$-integers of all $K^{C'}$, including $K$, have trivial class group. It suffices to include the places below prime ideals generating the class groups. Write $\operatorname{Div}_{K,S}$ for the free group on places of $K$ outside $S$ and $M_Q=X_*(Q)$. The first equation makes $\operatorname{div}(z_\sigma)$ a $1$-cocycle in
$$M_Q\otimes_{\mathbb Z}\operatorname{Div}_{K,S},\qquad
H^1(\Delta,M_Q\otimes_{\mathbb Z}\operatorname{Div}_{K,S})=0$$
Indeed $Q$ is induced, so both factors have permuted bases. On each orbit Shapiro's lemma gives the homomorphisms from a finite stabilizer to $\mathbb Z$, hence zero. Only finitely many orbits occur in any cocycle. The resulting coboundary comes from the divisor of some $r\in Q(K)$ by principality. The replacement above therefore makes $z$ a cochain of $S$-units.

Now $\operatorname{div}(t)$ is invariant by the second equation. At an orbit of places outside $S$ choose one place with cyclic decomposition group $C'$. Write its valuation in the chosen basis of $M^{C'}$. A generator of the distinguished degree $1$ prime of $K^{C'}$ off $S$, in the corresponding factor of $I$, supplies the given basis vector and has zero valuations on all other orbits. Multiplication by images of $I(F)$ thus reduces $t$ to $S$-units as well. In generators of $\mathcal O_{K,S}^\times$ the equations become integral linear equations and congruences for the torsion part. Smith normal form decides them.

At a finite place apply the normalized valuation $w$ to both equations and solve the resulting integral linear system. The differences of the $z$-valuations of any $2$ solutions are $1$-cocycles in $M_Q$. Again $H^1(\Gamma,M_Q)=0$, and $Q(K_w)$ realizes every valuation in $M_Q$. The same replacement therefore fixes the $z$-valuations at those of one integral solution. The remaining $t$-valuations differ by $M^\Gamma$. For ramification index $e$ and a uniformizer $\pi_v$ of $F_v$ we have
$$w(\nu(\pi_v))=e\nu\qquad(\nu\in M^\Gamma)$$
so it suffices to retain one choice in each class modulo $eM^\Gamma$.

Each choice leaves a compact product of unit groups. The solution scheme in restriction of scalars is smooth when nonempty. Indeed, after separable base change the factors of the restriction are permuted regularly. Every homogeneous solution has the form
$$z_\sigma=r^{-1}\sigma(r),\qquad t=a/u(r)$$
where $r$ runs through the restriction of scalars of $Q_{K_w}$ and $a$ through the descended $T_0$. To recover $r$, set its identity coordinate to $1$ and read the others from the cocycle. The second equation then says that $t\,u(r)$ descends. This parametrizes the homogeneous group by a torus, and translation gives the same smoothness for the inhomogeneous equations.

After fixing valuations and clearing denominators, test the equations modulo successive powers of $\pi_v$. Failure at some level is necessary and sufficient for nonexistence by compactness. In parallel use smooth affine charts on which a subset of equations generates the ideal and a corresponding Jacobian minor is nonzero. These charts can be found by polynomial ideal membership and the Jacobian criterion over $F_v$. Freeze the free coordinates at trial values. For integral equations with minor of valuation $d$, residual valuations greater than $2d$ give a Hensel lift, taking the approximation close enough that the lifting ball stays in the chart and the prescribed unit sets. A solution admits such approximations at all sufficiently high precisions. This proves termination even at bad reduction.

Finally the connected local image at a finite place is obtained from $T_0(F_v)$ by Lemma~\ref{sim:liftpoints}. Use valuations modulo $2eM^\Gamma$, since multiplication by $\nu(\pi_v)^2$ preserves all square classes. The output valuations are now fixed by the character matrices. At each target place with normalized valuation $w'$ the unit modulo the maximal ideal to power $2w'(2)+1$ fixes its square class by Hensel's lemma. Impose these finitely many residue conditions in turn on the torus descent equations and apply the same compact test. For each soluble component, a smooth local search on increasing bounded sets gives a point to the precision of its record. Translate the connected image by that record. Real signs are decided by real quantifier elimination, and complex places contribute nothing.
\end{proof}

Choose a finite set $S$ containing the bad places of Corollary~\ref{sim:induced} for $I$, the ramification of $K$ and all places of bad models of the groups and maps. Outside $S$ use smooth models with connected reductive identity component, finite \'etale component group and integral character maps, available by spreading out. Invert primes representing generators until the narrow class groups of all $K^{C'}$ off $S$ vanish, using ordinary class groups for function fields. Include the places used in Lemma~\ref{sim:compdata} and the supports of the records of the rational component representatives.

{\samepage
\begin{lemma}\label{sim:posrecords}
Let $I(F)^+$ denote the elements positive at every real embedding of the source fields. Then
$$j_v(J(F_v))=j_{I,v}(I(F_v))\quad(v\notin S),\qquad P=j_I(I(F)^+)+P_S$$
for a computable finite space $P_S$ of records supported on $S$.
\end{lemma}
\par}

\begin{proof}
Outside $S$ every invariant valuation vector is supplied by $I(F_v)$, and units give zero symbols. By Lemma~\ref{sim:liftpoints} this gives the connected image. Every component containing a local point has an integral representative. Its section of the finite \'etale component group extends over the valuation ring, the residue torsor has a point by Lang's theorem and smoothness gives a lift. Such a representative contributes zero.

Globally $\rho(I(F)^+)$ lifts to $H(F)$ by the real test. Given a torus point lifting to $H(F)$, cancel its valuations off $S$ by dividing by such images. For each basis vector use a totally positive generator of the required prime of $K^{C'}$ off $S$, with zero valuations at all other primes off $S$. Narrow principality gives this generator. The remaining points lie in
$$(M\otimes_{\mathbb Z}\mathcal O_{K,S}^\times)^\Delta$$
with all places above $S$ understood. Compute these invariants by integer linear algebra, retaining torsion. The maps to the real component groups are homomorphisms to finite groups. Evaluate them on generators and take the inverse image of the allowed components by integer linear algebra. Its records and the records of the rational component representatives span the required $P_S$.
\end{proof}

The positive signs in this decomposition matter. For instance the reduced norm of an invertible Hamilton quaternion over $\mathbb R$ is positive. A parameter of arbitrary sign in the quotient torus need not lift.

{\samepage
\begin{theorem}[Computing the $2$ obstructions]\label{sim:general}
Over a number field the fiber of Theorem~\ref{sim:affine} and both terms of its exact sequence admit finite binary presentations for every affine group scheme $J$ of finite type. Over global fields of odd positive characteristic the same holds for smooth $J$ whose identity component has split smooth unipotent radical with reductive quotient. The inputs include a $z$-extension after unipotent reduction, component representatives with Galois action, splitting fields and character maps. In both cases restriction is injective in odd separable degree when $J$ is connected or its geometric component group has odd order.
\end{theorem}
\par}

\begin{proof}
First suppose $J$ connected. Over a finite separable extension of odd degree lift a witness to $H$ and take the norm of its image in $T_0$. This norm passes the tests of Lemma~\ref{sim:liftpoints}. The real factors lift and the complex norms lie in the real identity component by connectedness. Apply the symbol and signature calculation of Corollary~\ref{sim:linkedodd}. If the geometric component group has odd order, first raise the witness to that order. This puts it in the identity component, preserving every square class and sign.

For the presentation restore the division coordinates freely and put
$$W=V+B,\qquad W_S=\{w\in W:\operatorname{supp}(w)\subset S\}$$
Compute $W_S$ locally by Lemma~\ref{sim:compdata}, including all allowed archimedean records. For the factors of $I$ take $H_I=\bigoplus_j Hom(L_j,\mathbb F_2)$ and $e_v$ as in Corollary~\ref{sim:induced} with $S$ in place of $T$.

Given $p\in H_I$, take an idele $t$ of $I$ positive at every real embedding with $\sum_v e_v(t_v)=p$. Uniformizers outside $S$ suffice by Corollary~\ref{sim:induced}. Define
$$W_S\oplus H_I\to W/j_I(I(F)^+),\qquad (w,p)\to w+j_I(t)$$
using only these positive lifts. For zero total $e$ and zero sign bits, Lemma~\ref{sim:idele} in each field gives a rational correction agreeing up to squares at $S$ and valuation parities elsewhere. Its real signs make it positive. This proves independence of lifts. Lemma~\ref{sim:posrecords} gives surjectivity by the local description outside $S$.

The kernel is generated by the pairs in the following table
$$
\begin{array}{|c|l|}\hline
\text{Pair}&\text{Conditions}\\ \hline
(j_{I,v}(u),e_v(u)) & v\in S\text{ finite},\quad u\in I(F_v)\\
(0,e_v(u))&v\notin S,\quad u\in I(F_v),\quad j_{I,v}(u)=0\\ \hline
\end{array}
$$
where local records are extended by zeros. Indeed a local input gives the indicated relation. Conversely divide a lifting idele in a relation by its positive rational witness. Its total $e$ and signs are unchanged. Its record now agrees with $w$ at $S$ and vanishes elsewhere, giving precisely the listed generators. Positive archimedean components contribute neither records nor $e$.

Use local square classes at finite places in $S$ and the table of Frobenius elements from Corollary~\ref{sim:induced} elsewhere. Divide also by $P_S+C$ in the first summand. By Lemma~\ref{sim:posrecords} the resulting quotient is $W/(P+C)$. The final operation is the kernel
$$\mathcal S_J(h)\simeq\ker\left(W/(P+C)\to\mathbb F_2^m,\quad r\to\left(\sum_w r_{iw}\right)_i\right)$$
by the proof of Theorem~\ref{sim:affine}. These symbol sums are well defined by reciprocity and evenness of the division sets. The image of $B^0$ and the quotient by that image give the $2$ terms of the sequence. Explicitly, the image of $B^0$ is obtained by inserting its generators as $(b,0)$ and reducing modulo the displayed relations and $P_S+C$. To evaluate $r\in W_0$, choose $t_v\in I(F_v)$ with $j_{I,v}(t_v)=r_v$ at its finitely many nonzero places off $S$. The input to the finite quotient is
$$\left(r|_S,\sum_{v\notin S}e_v(t_v)\right)$$
with identity inputs elsewhere. The relations with zero local record make this independent of all choices.
\end{proof}

The program \texttt{records.py} compares the presentation with direct elimination on finite binary systems. It keeps the real records separate from the positive source.

\section{Local isomorphism of orthogonal forms}
\label{form:sim}
Let $F$ be a global field of characteristic different from $2$ and let $N\ge2$. The classification by pairs in~\cite{series2} gives a concrete description of the localization map on Hopf forms of $F(O_N^+)=B(I_N)$. In the notation of Section~\ref{p:first} it is
$$
\begin{array}{ccc}
B(A,\sigma)&\to&\big(B(A_v,\sigma_v)\big)_v\\
\updownarrow&&\updownarrow\\
(A,\sigma)&\to&\big((A_v,\sigma_v)\big)_v
\end{array}
$$
where each entry stands for an isomorphism class. How large can a fiber of the top map be?

{\samepage
\begin{corollary}[Localization of Hopf forms]\label{form:hasse}
Let $\mathcal L(A,\sigma)$ be the fiber through $B(A,\sigma)$. For split $A$ it has one element. Otherwise $A=M_r(D)$ for a quaternion division algebra $D$ and $\sigma$ is adjoint to a skew-Hermitian form $h$. Then
$$
\#\mathcal L(A,\sigma)=\#\mathcal S_F(h)=
\begin{cases}
2^{s-2}&\delta\in F^{\times2}\\
2^{\max(0,s-b-1)}&\delta\notin F^{\times2}
\end{cases}
$$
where $s=\#R_D$, $\delta$ is the discriminant of $h$ and $b$ counts the places of $R_D$ where $\delta$ is nonsquare. Localization is injective in odd degree and in degree $2$. Its fiber sizes are unbounded in every even degree $N\ge4$.
\end{corollary}
\par}

\begin{proof}
The pairs become matrix algebras with transpose over a separable closure. Brauer reciprocity and equality of degrees identify the underlying algebra throughout a fiber. Since $\sigma$ identifies $A$ with its opposite and the index over $F$ equals the exponent,
$$2[A]=0,\qquad A\simeq M_N(F)\quad\text{or}\quad A\simeq M_r(D),\quad N=2r\text{ in the second case}$$
Thus in odd degree only the split case occurs.

Compose $\sigma$ with the transpose or the quaternionic conjugate transpose. The resulting automorphism is inner by Skolem-Noether. Squaring $\sigma$ forces the Gram matrix to be symmetric or skew for the corresponding operation. Orthogonal type selects
$$
\begin{array}{|c|c|c|}\hline
A&\sigma(X)&\text{Gram matrix}\\ \hline
M_N(F)&H^{-1}X^tH&H^t=H\\
M_r(D)&H^{-1}X^*H&H^*=-H\\ \hline
\end{array}
$$
since quaternion conjugation becomes symplectic after splitting. Conjugation by a unit acts by change of basis, and the same adjoint determines the matrix up to a central scalar. This gives similarity over $F$ and over each completion.

Apply the similarity principle for quadratic forms of Ono~\cite{Ono} in the split case, with the global field version in~\cite{formLUG}, and Theorem~\ref{form:count} in the other case. At $r=1$ the sole $a_1$ is nonsquare at every division place, so $b=s$. For $r\ge2$ use Corollary~\ref{v:rank}.
\end{proof}

The example of Lewis, Unger and Van Geel~\cite{formLUG} over $(-5,-13)_{\mathbb Q}$ has quaternion rank $3$ and already fails inside one local isometry class. Proposition~\ref{form:two} exhibits the separate obstruction to finding a common scalar. Indeed the pair $\langle i,j\rangle,\langle2i,j\rangle$ over $(21,777)_{\mathbb Q}$ would require the symbol $(\lambda,37)_v$ to be negative only at $2$. Thus the Hasse principle can fail already with $2$ division places.

\section{Compact families in degree 4}

Return to the compact pair of Theorem~\ref{v:pair}. The identities
$$i^2=-1,\qquad j^2=a^2-7,\qquad ij=-ji\qquad\Longrightarrow\qquad(ai+j)^2=-7$$
allow us to vary the quaternion algebra while keeping the discriminant fixed.

{\samepage
\begin{theorem}[A complete compact fiber]\label{p:family}
Let $a$ be a positive multiple of $4$ prime to $7$. Put $B=a^2-7$ and let $R$ be the set of primes $p=3\ (4)$ occurring to an odd power in $B$. Suppose $R$ is nonempty and fix $p_0\in R$. In the algebra $D=(-1,B)_{\mathbb Q}$ with generators $i,j$ as above, put
$$
c_U=\prod_{p\in U}p,\qquad H_U=\begin{pmatrix}c_Ui&0\\0&ai+j\end{pmatrix},
\qquad U\subset R-\{p_0\}
$$
The $B_{H_U}$ give, without repetition, the entire set of rational Hopf forms of $O_4^+$ locally isomorphic to $B_{H_\emptyset}$. All $2^{\#R-1}$ forms give the standard compact model at infinity.
\end{theorem}
\par}

\begin{proof}
Since $B=1\ (8)$ and $B>0$, the division places are precisely $R$. At every $p\in R$ we have $p\ne7$ and $a^2=7\ (p)$, so $7$ is a square in $\mathbb Q_p$. At infinity the real quadratic form has matrix
$$c_UI_2\oplus\begin{pmatrix}a&-\sqrt B\\-\sqrt B&a\end{pmatrix}$$
Both blocks are positive definite since $c_U>0$ and $a\pm\sqrt B>0$.

For a positive odd integer $c$ the negative symbols $(c,-1)_v$ at odd places occur precisely at the primes $p=3\ (4)$ where $c$ has odd valuation. For $c=c_U$ we obtain
$$
\operatorname{supp}(c_U,-1)=
\begin{cases}
U&\text{if }\#U\text{ is even},\\
U\cup\{2\}&\text{if }\#U\text{ is odd}
\end{cases}
$$
At a division place every scalar multiple of a quaternion line is isometric to it. At all remaining places outside this support the first entry is rescaled by a norm. At $2$ one can instead rescale the entire form and undo the change in the second entry, since $(ai+j)^2=-7$ is a local square. This proves local similarity.

The discriminant $7$ is globally nonsquare and $J=R$. By Theorem~\ref{sim:restriction} the coordinates of the forms are
$$H_U\to[\mathbf1_U]\in\mathbb F_2^R/\langle\mathbf1\rangle$$
Each vector class has a unique representative vanishing at $p_0$. Since the underlying central simple algebra is determined by the local data, Corollary~\ref{form:hasse} gives completeness.
\end{proof}

For each of the first $3$ nonzero sizes of $R$ we take the least admissible $a$. We omit the largest prime when forming the products $c_U$.
$$
\begin{array}{|r|r|l|r|}\hline
a&a^2-7&R&\text{Models}\\ \hline
8&57&3,19&2\\
692&478857&3,19,31,271&8\\
105344&11097358329&3,19,47,103,131,307&32\\ \hline
\end{array}
$$
In the last row $a^2-7=3\cdot19\cdot47\cdot103\cdot131\cdot307$. The $32$ scalars are just the positive divisors of $3\cdot19\cdot47\cdot103\cdot131$.

The program \texttt{compact.py} checks the symbol supports, positivity and binary coordinates. Among the $215$ allowed integers $a\le1000$ it finds $73$ split algebras, $140$ with $2$ division places and $2$ with $4$. There is no upper bound in this construction.

{\samepage
\begin{corollary}\label{p:arbitrary}
Even with the degree fixed at $4$ and the discriminant fixed at $7$, the number of mutually locally isomorphic rational models of compact $O_4^+$ is unbounded.
\end{corollary}
\par}

\begin{proof}
We first produce arbitrarily many primes $p=3\ (4)$ for which $7$ is a square modulo $p$. Given a finite list of odd primes, let $d$ be a positive even multiple of all of them. Then
$$7d^2-1=3\ (4),\qquad (7d)^2=7\ (p)\quad\text{for every prime }p\mid7d^2-1$$
At least one such prime is $3$ modulo $4$. It is outside the list and different from $7$.

For each chosen prime $p$, lift a root of $X^2-7$ modulo $p$ to a residue modulo $p^2$ which is not a root there. This is possible because exactly one of the $p$ lifts is a root. Impose these congruences together with $a=0\ (4)$ and $a=1\ (7)$. The Chinese remainder theorem gives a positive $a$ for which every chosen prime occurs to the first power in $a^2-7$. Further division primes only increase the count.
\end{proof}

\section{Derivations and the centroid}
The counting argument used a splitting field of the quaternion algebra and a comparison of quadratic forms. We now show how to read the binary coordinates directly from a $6$-dimensional Lie algebra. The classical degree-$4$ correspondence with quaternion algebras over quadratic \'etale centers is discussed in \cite{kmr}. Here the centroid and the $2$ places above each division prime can be calculated directly from the first derivatives.

{\samepage
\begin{definition}
For a Hopf algebra $C$ over $F$ let $\mathfrak d(C)$ consist of the linear forms $f:C\to F$ satisfying
$$f(xy)=\varepsilon(x)f(y)+f(x)\varepsilon(y)$$
These are the derivations at the counit, with Lie bracket $[f,g]=(f\otimes g-g\otimes f)\Delta$.
\end{definition}
\par}

Equivalently $\varepsilon+tf$ is an algebra map to the dual numbers $F[t]/(t^2)$. The bracket is the commutator of convolution.

{\samepage
\begin{lemma}\label{iv:skew}
For an orthogonal pair $(A,\sigma)$ we have an isomorphism
$$\mathfrak d(B(A,\sigma))\to\{X\in A:\sigma(X)+X=0\},\qquad f\to(id\otimes f)U$$
with the ordinary commutator on the right.
\end{lemma}
\par}

\begin{proof}
In the relations of Section~\ref{p:first} substitute $1+tX$ for $U$. Both products give
$$(1+t\sigma(X))(1+tX)=1+t(\sigma(X)+X)$$
so each skew element gives one derivative and conversely. On evaluating the generating tensor the coproduct sends convolution to matrix multiplication. Subtracting the reverse product gives the assertion, the full orthogonal case of~\cite{series1}.
\end{proof}

Apply this to Theorem~\ref{p:family}. Keep $a,B,D,R,p_0$ as there, and for $S\subset R-\{p_0\}$ write
$$c=\prod_{p\in S}p,\qquad y=ai+j,\qquad y^2=-7,\qquad H_c=diag(ci,y)$$
How much of $S$ can we recover after forgetting the matrices and keeping just the abstract Lie algebra?

{\samepage
\begin{theorem}[Recovery from first derivatives]\label{iv:centroid}
For fixed $a$ and $p_0$ as above, the abstract rational Lie algebra of first derivatives of the full Hopf form defined by $H_c$ determines $S$. This separates all $2^{\#R-1}$ representatives of Theorem~\ref{p:family}.
\end{theorem}
\par}

\begin{proof}
By Lemma~\ref{iv:skew} we need only the Lie algebra $\mathfrak k$ of matrices $X\in M_2(D)$ with $\bar X^t H_c+H_c X=0$. Solving the diagonal and off-diagonal equations gives their rational span in the form
$$
E={diag}(i,0),\quad F={diag}(0,y),\quad
Z(z)=\begin{pmatrix}0&z\\(c/7)y\bar z i&0\end{pmatrix}\quad(z\in D)
$$
Define a rational endomorphism $t$ by
$$tE=F,\qquad tF=7E,\qquad tZ(z)=Z(izy)$$
Then $t^2=7$. Put $K=\mathbb Q(t)$. The vectors $e=E$, $f=Z(1)$ and $g=Z(i)$ form a $K$-basis, since $1,i,iy,-y$ span $D$ over $\mathbb Q$.

The bracket table in this basis is
$$[e,f]=g,\qquad [e,g]=-f,\qquad [f,g]=\alpha e,\qquad \alpha=\frac{2c}{7}(a-t)$$
To check $K$-bilinearity, first observe that $[E,Z(z)]=Z(iz)$ and $[F,Z(z)]=Z(-zy)$. Write $L=[f,g]=(2c/7)(aE-F)$. Using $iy+yi=-2a$ in the off-diagonal products gives
$$[f,tf]=[g,tg]=0,\qquad [tf,g]=[f,tg]=tL,\qquad [tf,tg]=7L$$
These relations verify the table on the full rational basis.

We can recover $K$ intrinsically as the centroid
$$\{T\in End_{\mathbb Q}(\mathfrak k):T[x,y]=[Tx,y]=[x,Ty]\}$$
Indeed $K$ acts by such maps. Conversely $Te\in\ker(ad\,e)=Ke$. Subtract that scalar multiple of the identity from $T$. The resulting map kills $e$, hence $[e,\mathfrak k]=Kf+Kg$ and then $[Kf,g]=Ke$. Thus any rational isomorphism is semilinear for a single automorphism of $K$.

In the basis $e,f,g$, minus half the Killing form over $K$ is $\langle1,\alpha,\alpha\rangle$. Each $p\in R$ splits into $2$ places $w_+,w_-$ of $K$. Since $(a-t)(a+t)=B$ their valuations are
$$
\begin{array}{|c|c|c|}\hline
w&t\ (p)&v_w(\alpha)\\ \hline
w_+&a&v_p(c)+v_p(B)\\
w_-&-a&v_p(c)\\ \hline
\end{array}
$$
The form is anisotropic precisely at the place of odd valuation. Indeed $p=3\ (4)$, so nonzero sums of $2$ squares over $\mathbb Q_p$ have even valuation, and all units occur by the finite-field norm and lifting. We have proved
$$p\in S\quad\Longleftrightarrow\quad\langle1,\alpha,\alpha\rangle\text{ is anisotropic at }w_-$$
Conjugating $K$ exchanges the $2$ places at every prime simultaneously. The condition $p_0\notin S$ fixes the choice and recovers $S$.
\end{proof}

At $a=692$ we have $R=\{3,19,31,271\}$. Fixing $p_0=271$ leaves $3$ independent choices. We record a $1$ precisely when the minus place is anisotropic.

\begin{center}

\begin{tabular}{|l|rrrrrrrr|}
\hline
Scalar $c$ &1&3&19&31&57&93&589&1767\\
\hline
$S$ on $(3,19,31)$ &000&100&010&001&110&101&011&111\\
\hline
\end{tabular}
\end{center}

Running \texttt{python3 easiness-first.py} checks $4440$ brackets for $296$ models with $a\le1000$ and lifts both roots at each prime. The independent calculation in \texttt{centroid.py} starts with the Gram matrices alone. It solves the skew and centroid equations and restricts the Killing form to the $2$ local ideals, without using the bracket table. The completeness of the list follows from Theorem~\ref{p:family}. The individual Lie algebras are isomorphic over every completion of $\mathbb Q$, since the Hopf forms are. The obstruction lies in making the choices compatible over $\mathbb Q$.

\section{Projective forms and word reversal}

What remains of a form of $O_N^+$ when we pass to $PO_N^+$? On quadratic words we have the operation
$$r(u_{ij}u_{kl})=u_{kl}u_{ij}$$
Keeping this operation makes a difference even for the $8$ rational models at $a=692$.

Let $F$ have characteristic $0$ and $N\ge2$. For $A=M_N(F)$ with $tr(x)=Tr(x)/N$ we have
$$G=G^+(A)=PO_N^+,\qquad E_N=F(G)=F(O_N^+)_{\rm even}$$
The products $u_{ij}u_{kl}$ generate $E_N$. Indeed, the universal coaction preserving $tr$ is given by
$$\alpha(e_{jl})=\sum_{i,k}e_{ik}\otimes u_{ij}u_{kl}$$
as in \cite{banica,p:grom}. For every form of $O_N^+$ both the even algebra and the restriction of word reversal $r$ descend to $F$.

{\samepage
\begin{lemma}[Forgetting the reversal]
Forms of $E_N$ correspond to central simple algebras $A$ of degree $N$. With reversal the correspondence is
$$(E_N,r)\ \longleftrightarrow\ (M_N(F),{}^t),\qquad (E,r_E)\ \longleftrightarrow\ (A,\sigma)$$
where $(E,r_E)$ is a form of $(E_N,r)$ and $\sigma$ is an orthogonal involution. Forgetting $r_E$ amounts to forgetting $\sigma$.
\end{lemma}
\par}

\begin{proof}
Over $\bar F$ every Hopf automorphism of $E_N$ comes from conjugation by a matrix $P$ on $M_N$, by the isomorphism theorem of \cite{series1} based on Mrozinski's reconstruction \cite{p:mroz}. The automorphism group is $PGL_N$. On the coefficients of $\alpha$ we obtain
$$\theta_P(u_{ij}u_{kl})=(P^{-1}uP)_{ij}(P^tuP^{-t})_{kl},\qquad r\theta_P r=\theta_{P^{-t}}$$
Thus $\theta_P$ commutes with $r$ precisely when $P^{-t}$ and $P$ agree up to a scalar, or equivalently when $P^tP$ is scalar.

The centralizer is therefore the group of projective similitudes. Its elements are exactly the restrictions of the changes of orthogonal generators of the full algebra. Galois descent gives the same pairs $(A,\sigma)$ as for $B(I_N)$. Using the whole group $PGL_N$ instead gives the underlying algebra $A$.
\end{proof}

We can now compare the corresponding local problems.

{\samepage
\begin{proposition}
Over a number field the Hasse principle holds for forms of $PO_N^+$ in every degree. For forms of $(E_N,r)$ it holds in odd degree and in degree $2$. In each even degree $N\ge4$ the local isomorphism fibers of the pairs have unbounded size.
\end{proposition}
\par}

\begin{proof}
For central simple algebras $A,B$ of the same degree, Brauer reciprocity gives
$$A_v\simeq B_v\ \text{for all }v\quad\Longrightarrow\quad [A]=[B]\text{ in }Br(F)\quad\Longrightarrow\quad A\simeq B$$
With reversal apply the classification of pairs and Corollary~\ref{form:hasse}.
\end{proof}

At $a=692$ we obtain a single rational projective Hopf algebra $E$ with $8$ reversals. These are pairwise conjugate over each completion and pairwise nonconjugate over $\mathbb Q$. At infinity all $8$ give, after complexification, the compact quantum group $PO_4^+$. Thus the choice of star matters even at the projective level.

Let $I=\ker\varepsilon$ in $E$ and let $C_d$ be the space of coefficients of degree at most $d$. By \cite{series1} distributions separate $E$, with the same sharp order bound $2d$ for all $8$ realizations. For instance the quotient map induces
$$C_2\ \simeq\ E/I^5,\qquad \dim_{\mathbb Q}C_2=\dim_{\mathbb Q}E/I^5=43907$$
in every case. Keeping the reversal on the Lie algebra of first derivatives already recovers the orthogonal pair by \cite{series1}. In this family even the fixed Lie subalgebra suffices by Theorem~\ref{iv:centroid}.

The same argument applies to the whole family.

{\samepage
\begin{theorem}[A common projective form]
For every $m\ge1$ there are rational Hopf forms $B_1,\ldots,B_m$ of $O_4^+$ with a common underlying central simple algebra and discriminant $7$, compact at infinity, such that
$$B_i\otimes_{\mathbb Q}\mathbb Q_v\simeq B_j\otimes_{\mathbb Q}\mathbb Q_v\quad\text{for every }v,\qquad \mathfrak d(B_i)\not\simeq\mathfrak d(B_j)\quad(i\ne j)$$
Here the Lie algebras are compared over $\mathbb Q$. The $B_i$ are pairwise nonisomorphic and their projective versions give isomorphic rational forms of $PO_4^+$.
\end{theorem}
\par}

\begin{proof}
Choose $a$ as in Corollary~\ref{p:arbitrary} with $2^{\#R-1}\ge m$. Theorem~\ref{p:family} gives the local isomorphisms and the common algebra $M_2(D)$. Forgetting the involution gives the same projective form in every case. Theorem~\ref{iv:centroid} distinguishes the Lie algebras of the full forms.
\end{proof}

We can dispense with the congruence conditions on a representative of the discriminant. The exceptional isomorphism of type $D_2$ explains the role of the centroid in this construction.

{\samepage
\begin{proposition}\label{iv:fourdata}
Over a field $F$ of characteristic $0$, the Lie algebra of first derivatives of a form of $F(O_4^+)$ determines the form. Its centroid is the quadratic \'etale discriminant algebra $Z$. The remaining datum is a quaternion algebra $Q$ over $Z$, up to transport by $Aut_F(Z)$. For $Z=F\times F$ the $2$ quaternion factors are unordered.
\end{proposition}
\par}

\begin{proof}
By the degree $4$ Clifford and norm correspondence of Knus, Merkurjev, Rost and Tignol~\cite{kmr}, the orthogonal pair is the norm from $Z$ of $Q$ with quaternion conjugation. Over a separable closure $L$ the pair becomes the tensor product of $2$ copies of $M_2(L)$ with symplectic involutions. Each involution fixes just the scalar line, so the skew subspace of the tensor product is
$$(\mathfrak{sl}_2(L)\otimes 1)\oplus(1\otimes\mathfrak{sl}_2(L))$$
The $2$ summands commute. The description respects both the independent inner changes of coordinates and the interchange of factors. By Lemma~\ref{iv:skew} the descended Lie algebra is $\mathfrak{sl}_1(Q)$ viewed over $F$.

The $2$ simple ideals over $L$ are perfect with irreducible adjoint representations. Their direct sum has centroid $L\times L$, with the same permutation of factors as for the center of $Q$. Descent gives $Z$. Any $F$-isomorphism of Lie algebras is therefore linear over the induced identification of the centers.

On each field factor adjoin a unit to the traceless space and set
$$xy=\frac{\kappa(x,y)}8\,1+\frac{[x,y]}2$$
where $\kappa$ is the Killing form over that factor. After splitting, Cayley-Hamilton gives $xy+yx=Tr(xy)1$ and $\kappa(x,y)=4Tr(xy)$ as in \cite{series1}. This recovers $Q$. Taking the norm recovers the pair and hence the Hopf form.
\end{proof}

We use the freedom to choose the ramification of $Q$ over a fixed set of places of $F$.

{\samepage
\begin{theorem}\label{iv:simultaneous}
Let $F$ be a number field with $r_1$ real places. Choose $\delta_1,\ldots,\delta_l\in F^\times$, $l\ge1$, positive at every real place, and set $Z_j=F[X]/(X^2-\delta_j)$. Let $S$ consist of $s>0$ finite places splitting in every $Z_j$, with $s$ even. There is a common central simple algebra $A$ of degree $4$, ramified precisely at $S$, supporting for each $j$ an entire local isomorphism fiber $\mathcal F_j$ of forms of $F(O_4^+)$ of discriminant $\delta_j$, compact at every real place. Its size is
$$
\#\mathcal F_j=\begin{cases}
2^{s-1}& Z_j\text{ a field}\\
2^{s-2}& Z_j=F\times F
\end{cases}
$$
Within each fiber the Lie algebras of first derivatives are pairwise nonisomorphic. All the projective forms without reversal agree, even across fibers. One can make $s$ arbitrarily large while avoiding any prescribed finite set of finite places.
\end{theorem}
\par}

\begin{proof}
Fix $Z=Z_j$. At each $v\in S$ mark the $2$ lifts $v_0,v_1$. For a vector $b\in\mathbb F_2^S$ prescribe the ramification of $Q$ by
$$R_Q=\{\text{both lifts of every real place}\}\cup\{v_{b_v}:v\in S\}$$
There is no ramification at complex places. If $Z$ is a field, $2r_1+s$ is even. For $Z=F\times F$ label the factors consistently and require $\#\{v:b_v=0\}=r_1\ (2)$. This makes both counts even. The quaternion ramification theorem \cite{Voight} gives exactly one algebra over the marked center for each admissible vector.

At a split place the norm algebra is the tensor product of the $2$ local quaternion algebras. At a nonsplit place $Q$ is split and the corestriction of its Brauer class is zero. Hence $A=M_2(D)$ with $R_D=S$, independently of $j$ and $b$.

At a real place the identification
$$\mathbb H\otimes_{\mathbb R}\mathbb H\to End_{\mathbb R}(\mathbb H),\qquad x\otimes y\to(z\to xz\bar y)$$
takes quaternion conjugation on the $2$ factors to the adjoint for the positive norm. Indeed the adjoint of the displayed operator corresponds to $\bar x\otimes\bar y$. This gives the compact pair.

Locally we may interchange the lifts separately at each split place. Globally the only interchange is $b\to b+\mathbf1$. It acts freely since $S\ne\emptyset$. Dividing the $2^s$ or $2^{s-1}$ admissible vectors by this action gives the stated counts.

A locally isomorphic pair has the same discriminant square class by the local test for squares. Over the identified center it has the same unordered local ramification pattern by Proposition~\ref{iv:fourdata}, hence occurs on the list. That proposition separates the Lie algebras. Forgetting the involution gives the common projective form by \cite{series1}. Finally Chebotarev supplies infinitely many places splitting completely in the compositum of the quadratic fields.
\end{proof}

For instance, take $F=\mathbb Q$ and the $4$ classes $2,3,5,7$. With the extra condition $p=3\ (4)$ of Section 8 the first primes are $311,479,719,839$. Take these $4$ primes for $S$. We obtain $8$ compact models for each discriminant, all with the same projective form. The full count in \texttt{splitting.py} is
$$\#\left\{11\le p\le10^7:\ p\text{ prime},\ p=3\ (4),\ \left(\frac{d}{p}\right)=1\ \text{for }d=2,3,5,7\right\}=20768$$
The same $4$ primes work for all $16$ products of subsets of $\{2,3,5,7\}$, including the empty product. The $15$ nonsquare classes give $8$ models each. The parity condition on the $2$ quaternion factors leaves $4$ models for the trivial class. Thus $15\cdot8+4=124$ distinct rational forms share one projective form.

We can also read the entire similarity fiber directly from the Clifford algebra. This gives another proof of the count and the restriction law in degree $4$.

{\samepage
\begin{corollary}[Clifford description]\label{v:clifford}
Let $(A,\sigma)$ be an orthogonal pair of degree $4$ over a number field $F$, with discriminant $\delta$, center $Z=F[X]/(X^2-\delta)$ of its Clifford algebra $Q$ and nontrivial automorphism $\iota$ of $Z$. Put
$$J=\{v:Z_v\simeq F_v\times F_v,\ A_v\text{ nonsplit}\}$$
The local isomorphism fiber consists of the quaternion algebras $Q'$ over $Z$ such that
$$Q'_v\simeq Q_v\quad\text{or}\quad Q'_v\simeq\iota Q_v\qquad\text{as }Z_v\text{-algebras}$$
at each $v$, modulo one global conjugation. The resulting space is $W_\delta(J)$, with restriction given by copying coordinates to the places of odd local degree.
\end{corollary}
\par}

\begin{proof}
Local isomorphisms fix the global square class $\delta$. Mark the center by an identification with $Z$. Proposition~\ref{iv:fourdata} gives the stated local alternatives, where $\iota Q$ denotes transport of structure. If $Z_v$ is a field, its automorphism preserves the local invariant. If $Z_v$ splits, write $Q_v=Q_1\times Q_2$. Then
$$[A_v]=[Q_1]+[Q_2],\qquad
Q_v\not\simeq\iota Q_v\quad\Longleftrightarrow\quad [A_v]\ne0$$
since conjugation interchanges the factors. Thus precisely the places of $J$ allow a choice.

At such a place a switch moves one ramification point to the other lift. For a field $Z$ this preserves the parity of the total ramification set. For $Z=F\times F$ it changes the parity on each factor, so an even number of switches is necessary and sufficient. Quaternion reciprocity~\cite{Voight} realizes each admissible vector uniquely over the marked center. Forgetting the marking identifies complementary vectors, giving $W_\delta(J)$ with the original pair as origin.

Under a finite extension each local invariant is multiplied by the local degree. Thus a switch survives exactly at the odd-degree lifts of its place. If a field center becomes split, the extension has even degree, so the number of such lifts over each place is even. This gives the required parity in the split center as well.
\end{proof}

\section{Integral models on a fixed order}

Suppose the rational involutions are isomorphic at every completion. Which ones can be realized on the same integral algebra? Even when all the local models exist, the choice of the order can select just half the rational classes.

Let $F$ be a global field of characteristic different from $2$. Fix a nonempty finite set $S$ containing the archimedean and dyadic places. For a quaternion division algebra $D$ and $r\ge2$ put
$$\mathcal O=\mathcal O_{F,S},\qquad A=M_r(D),\qquad \Lambda\subset A$$
where $\Lambda$ is a fixed Azumaya $\mathcal O$-order. Then $R_D\subset S$, since Azumaya algebras split over complete discrete valuation rings with finite residue fields.

Fix an adjoint $\tau_h$ as in Section~\ref{form:sim}. At $v\in S$ keep its rational local type. At each $v\notin S$ prescribe an orthogonal involution $\tau_v$ on $\Lambda_v$ with
$$(\Lambda_v,\tau_v)\otimes_{\mathcal O_v} F_v\simeq (A_v,\tau_h),\qquad \tau_v=\tau_h\quad\text{almost everywhere}$$
We ask which rational classes admit an involution on $\Lambda$ realizing all the prescribed integral isomorphism classes. For each such class we also count the integral models up to isomorphism. By the classification of pairs in Section 9 of \cite{series2}, this gives the integral models of the corresponding orthogonal Hopf forms on the fixed Azumaya algebra.

The rational and integral data belong to different finite groups. On the rational side let $\delta$ be the discriminant of $h$ and put
$$J=\{v\in R_D:\delta\in F_v^{\times2}\},\qquad W=W_\delta(J)$$
By Theorem~\ref{sim:restriction} the local similarity fiber is $W$, with origin $\tau_h$. We take binary vectors on $J$ modulo constants, imposing even sum before quotienting when $\delta$ is globally square. For $h_c$ obtained by replacing $i_1$ by $ci_1$, the support of the representative vector is $\operatorname{supp}(c,i_1^2)\cap J$.

On the integral side let $C$ be the ideal class group of $\mathcal O$ in which we divide by principal ideals generated by elements positive at every real division place of $D$. Let $\rho$ count those places and put $E=F[X]/(X^2-\delta)$, so $E=F\times F$ for square $\delta$. For $v\notin S$ the valuations of local norms from $E_v$ form $f_v\mathbb Z$, where
$$
f_v=\begin{cases}
2 & E_v/F_v\text{ an unramified quadratic field}\\
1 & \text{otherwise}
\end{cases}
\qquad C_E=\langle f_v[v]:v\notin S\rangle\subset C,\qquad Q=C/rC_E
$$
Here $[v]$ is the class of the prime ideal. We write these groups additively.

We recall the orbit calculation of \cite{series4}. Let $G=GL_1(A)$ act on involutions on the right by transport of structure, so $g$ changes a Gram matrix $h$ to $g^*hg$. Write $\nu$ for reduced norm and $\mathbb A^S$ for the adeles away from $S$. For an involution $x$ with stabilizer $H$ and $g\in G(\mathbb A^S)$ put
$$K=\prod_{v\notin S}\Lambda_v^\times,\qquad K_g=H(\mathbb A^S)\cap gKg^{-1},\qquad \mathcal D(J',L)=J'(F)\backslash J'(\mathbb A^S)/L$$
where $L$ is a compact open subgroup of $J'(\mathbb A^S)$.

{\samepage
\begin{lemma}[Integral orbits]\label{form:translate}
The prescription $(x\cdot g)\cdot K$ contains a rational translate of $x$ precisely when
$$\nu(g)\in\nu(G(F))\nu(H(\mathbb A^S))\nu(K)$$
The rational translates in this prescription, modulo $G(F)\cap K$, correspond bijectively to the fiber over $[1]$ of the map
$$\mathcal D(H,K_g)\to\mathcal D(G,K),\qquad [h]\to[hg]$$
which we call the translated class map.
\end{lemma}
\par}

\begin{proof}
A rational translate in the prescription gives a factorization $hgk=\gamma$ with $h\in H(\mathbb A^S)$, $k\in K$ and $\gamma\in G(F)$. Taking norms gives the condition. Conversely use the orbit criterion of \cite{series4}. Indeed $SL_1(A)$ is noncompact at a place of $S$ since $r\ge2$. Once the norms agree, strong approximation for this group supplies a rational approximation to the remaining norm-one element in the required open unit coset. The rational norms are exactly the elements positive at the real division places.

For a class in the principal fiber choose $hgk=\gamma$ as above and take $x\cdot\gamma$. Left multiplication of $h$ by $H(F)$ accounts for the choice of rational stabilizer. Right multiplication by $K_g$ accounts for the unit representative in the coset. These are precisely the identifications needed modulo $G(F)\cap K$, as in \cite{series4}.
\end{proof}

We now express the norm condition as a single affine equation on the rational fiber.

{\samepage
\begin{theorem}[Selection on a fixed Azumaya order]\label{form:select}
There exist $d_h\in Q$ and a homomorphism $\Phi:W\to Q[2]$ such that the realizable classes are
$$\{u\in W:d_h+\Phi(u)=0\}$$
The map $\Phi$ is independent of the chosen local integral models. Its rank satisfies
$$
\operatorname{rank}\Phi\le\max(0,\rho-1)+
\begin{cases}
1 & \delta\notin F^{\times2}\text{ and }J=R_D\\
0 & \text{otherwise}
\end{cases}
$$
For odd $r$ the rank is always at most $1$. Thus if $\rho=0$ or $r$ is odd, the realizable set is empty, half the fiber or the full fiber.
\end{theorem}
\par}

\begin{proof}
Choose $g_v$ carrying $\tau_h$ to $\tau_v$ for $v\notin S$, with $g_v=1$ almost everywhere. Put
$$d_h=\left[\sum_{v\notin S}v(\operatorname{Nrd}g_v)[v]\right]\in Q$$
To check independence of the transports, consider the changes on the integral and rational sides separately.

First $\Lambda_v\simeq M_{2r}(\mathcal O_v)$. Its automorphisms are inner by units, as is seen by using the images of the matrix units to choose bases of the free rank-one summands. The reduced norms of these units fill $\mathcal O_v^\times$.

Next the rational stabilizer is the similitude group of a quadratic form $q$ of dimension $2r$ and signed discriminant $\delta$. The change in the Hasse invariant under scaling and local classification give
$$\lambda q\simeq q\quad\Longleftrightarrow\quad\lambda\in N_{E_v/F_v}(E_v^\times)$$
Taking determinants in $P^tqP=\lambda q$ gives $\det P=\pm\lambda^r$. Thus stabilizer determinants have valuations exactly $rf_v\mathbb Z$, independently realizable at any finite set of places. Together these changes give $rC_E$, with the signs in $C$ accounting for the rational norms. This proves that $d_h$ is well defined.

By Lemma~\ref{form:translate}, $d_h=0$ is necessary and sufficient for $\tau_h$. A rational translate preserving $\Lambda_v$ at every $v\notin S$ preserves $\Lambda$ by intersection. The involution is orthogonal integrally by faithfully flat local verification. After local splitting, the invertible symmetric Gram matrix becomes the identity fpqc locally since $2$ is a unit.

To vary $h$, lift $u\in W$ linearly to an allowed vector on $J$. If $R_D-J$ is nonempty, use one fixed extra coordinate to extend this vector to even sum on $R_D$. Otherwise take the vector itself. Write $U$ for its support on $R_D$ and put
$$\varepsilon=\#U\ (2),\qquad a_1=i_1^2$$
Odd sum is possible only when $J=R_D$ and $\delta\notin F^{\times2}$. In this case fix an unramified inert finite place $w\notin S$ of $E$ by Chebotarev. Reorder the entries of $h$ so that $a_1$ is nonsquare at $w$, using $\delta=\prod_j i_j^2$ modulo squares. In all other cases omit terms involving $w$.

As in Section~\ref{q:sim} choose $c\in F^\times$ with
$$
\operatorname{supp}(c,a_1)=
\begin{cases}
U & \varepsilon=0\\
U\cup\{w\} & \varepsilon=1
\end{cases}
$$
The indicated set is even and $a_1$ is nonsquare at every division place. Thus $h_c$ represents $u$. For $v\notin S$ choose $P_v$ with
$$P_v^* h P_v=\lambda_v h_c,\qquad \lambda_v=1\quad\text{unless }\varepsilon=1\text{ and }v=w$$
In the exceptional case take a uniformizer at $w$, which gives the required change in the Hasse invariant. The $P_v$ can be taken integral invertible almost everywhere. Indeed the rescaling of the first entry then comes from a norm from $F_v[i_1]$, and outside finitely many places one can take a unit in the split or unramified order.

The changed entry has reduced norm multiplied by $c^2$, so $\operatorname{Nrd}(P_v)=\pm c\lambda_v^r$. Transport from $\tau_{h_c}$ to the same targets by $P_v^{-1}g_v$. Subtracting the $2$ norm classes gives
$$\Phi(u)=d_{h_c}-d_h=-[(c)_{\mathcal O}]-\varepsilon r[w]\quad\text{in } Q$$
The transports $g_v$ have disappeared. The difference is independent of the choices of representatives since rational conjugation leaves the obstruction class unchanged.

At a real division place $a_1<0$, so $c$ is negative there precisely when that place lies in $U$. These signs determine $[(c)_{\mathcal O}]$. Weak approximation gives a homomorphism from sign vectors to principal classes in $C$. Its kernel contains the all-negative vector, represented by the unit $-1$. Thus its rank is at most $\max(0,\rho-1)$. The other term has order dividing $2$ since $2[w]\in C_E$. Both terms depend linearly on $u$ by the choice of lifts. This proves the first rank bound.

For odd $r$ every real division place lies outside $J$, since every pure quaternion square there is negative. If $\rho>0$, only the single extra coordinate used for parity can contribute a real sign and $\varepsilon=0$. If $\rho=0$, only the term at $w$ can contribute. Thus the rank is at most $1$ in either case. Every nonempty solution set is a coset of $\ker\Phi$, giving the stated alternatives.
\end{proof}

What if only the rational local types are given? At each place the question reduces to finding a unimodular representative up to similarity.

{\samepage
\begin{corollary}[No prescribed integral classes needed]
Keep the fixed order and rational local types of Theorem~\ref{form:select}. At $v\notin S$ let $q$ be a symmetric Gram matrix of the adjoint after splitting. A local integral model exists precisely when both conditions
$$v(\det q)=0\ (2),\qquad \big(\delta\notin F_v^{\times2}\ \text{or}\ w(q)=0\big)$$
hold, where $w$ is the additive quadratic Hasse invariant. Such a model is unique up to integral isomorphism. Thus the selection test applies with no prescribed integral classes.
\end{corollary}
\par}

\begin{proof}
If an adjoint preserves the matrix order, composing it with transpose gives an automorphism of the order, hence conjugation by a unit. The Gram matrix is therefore a scalar times an invertible integral matrix. Conversely each such matrix defines an integral adjoint.

Since $2$ is a unit, a unimodular form diagonalizes with unit entries and has zero Hasse invariant. Rescaling gives
$$v(\det(\lambda q))=v(\det q)+2r\,v(\lambda),\qquad w(\lambda q)=w(q)+(\lambda,\delta)$$
in the valuation group and the local Brauer group respectively. This proves necessity. Under the stated conditions one can rescale to Hasse invariant zero and choose a unit $u$ representing the determinant class. By local quadratic classification the rescaled form is isometric to $\langle1,\ldots,1,u\rangle$.

$2$ unimodular representatives in the same rational similarity class have the same unit determinant square class since the dimension is even. Their reductions are isometric over the finite residue field by dimension and determinant. To lift, for $B$ and $B+E$ with $E$ symmetric of positive valuation put $P=1+\tfrac12 B^{-1}E$. Then
$$P^tBP=B+E+\frac14 EB^{-1}E$$
so each step doubles the precision. Completeness gives an integral isometry, proving uniqueness. Outside finitely many places $\tau_h$ already preserves the order, giving the required restricted local prescription.
\end{proof}

Theorem~\ref{form:select} can select just one of $2$ classes passing all local tests.

{\samepage
\begin{example}[Exactly one of $2$ rational classes]\label{form:half}
Over $F=\mathbb F_3(t)$ take
$$a=t^2+1,\qquad d=t^2+t+2,\qquad D=(a,d),\qquad h=\langle i,j,ij\rangle,\qquad i^2=a,\quad j^2=d$$
Both polynomials are irreducible. At a root $\alpha$ of $a$, $d(\alpha)=1+\alpha$ has norm $2$ to $\mathbb F_3$ and is nonsquare. The residue at $d$ is nonsquare by reciprocity. Indeed the other finite symbols are unit symbols and at infinity both entries are squares. Thus
$$R_D=S=\{a,d\},\qquad \delta=-a^2d^2,\qquad E=\mathbb F_9(t)$$
Both places of $S$ split in $E$. Hence the rational fiber has $2$ elements. The projective line has class group $\mathbb Z$ by degree, and both deleted places have degree $2$. Odd degree places are inert and even degree places split, so
$$C=\mathbb Z_2,\qquad C_E=0,\qquad Q=\mathbb Z_2,\qquad \Phi(1)=-3[w]\ne0$$
where $1$ denotes the nonzero class of $W$ and $w$ is inert. Thus exactly one class occurs on any fixed order realizing the base class.
\end{example}
\par}

To exhibit such an order, at the finite places outside $S$ take the $3$ by $3$ matrix algebra over the order with basis $1,i,j,ij$. The quaternion order is Azumaya by reduction to the nonsingular quaternion algebra over the residue field, and all Gram entries are units.

At infinity put $\pi=1/t$. We have
$$(\pi i)^2=1+\pi^2,\qquad (\pi j)^2=1+\pi+2\pi^2$$
Both are square units. Under split Morita equivalence the first $2$ binary blocks are hyperbolic, since their signed discriminants are squares. Each admits a unimodular lattice. For the third block, scaling the basis by $\pi$ replaces $ij$ by $(\pi i)(\pi j)$, a unit in the split quaternion order with these normalized generators.

Take the endomorphism order of the orthogonal sum lattice at infinity. The orders patch by lattice intersection as in \cite{series4}. The resulting $\Lambda$ is Azumaya locally everywhere on $\operatorname{Spec}\mathcal O$ and is stable under $\tau_h$. For its induced integral classes $d_h=0$, so the other rational Hopf class has no such model on $\Lambda$.

The program \texttt{arithmetic5.py} checks the $2$ nonsquare residues in Example~\ref{form:half} and the parity calculation in the signed class group.

Finally we pass from conjugation by units to all automorphisms of the order.

{\samepage
\begin{corollary}[Counting models modulo all order automorphisms]\label{form:integralcount}
For each surviving rational class in Theorem~\ref{form:select} choose its transport $g$ and stabilizer $H$. Take the fiber over $[1]$ in Lemma~\ref{form:translate} and divide by the action of the subgroup of the ordinary ideal class group given by
$$\mathcal N=\{[I]\in\operatorname{Cl}(\mathcal O):[I^{2r}]=0\text{ in }C\}$$
The sum of these finite orbit counts is the number of integral isomorphism classes on the given order.
\end{corollary}
\par}

\begin{proof}
The signed condition is independent of the ideal representative since $2r$ is even. The principal fiber counts models up to $\Lambda^\times$. Every order automorphism extends to $A$ and is inner there by Skolem-Noether. By the matrix-unit argument in Theorem~\ref{form:select} and intersection of the local orders, the rational normalizer is
$$N_{G(F)}(\Lambda)=\{g\in G(F):g_v\in F_v^\times\Lambda_v^\times\text{ for every }v\notin S\}$$
The valuations of the scalar parts define an ideal class. Its kernel is precisely $F^\times\Lambda^\times$.

For a scalar idele $z$ representing $I$ we have $\nu(z)=z^{2r}$. The orbit calculation of \cite{series4} with trivial stabilizer gives
$$zK\cap G(F)\ne\emptyset\quad\Longleftrightarrow\quad [I^{2r}]=0\text{ in }C$$
since all local unit norms occur. Hence $N_{G(F)}(\Lambda)/(F^\times\Lambda^\times)\simeq\mathcal N$. Any rational normalizer representing a class acts on the unit orbits of the principal fiber. This is well defined and identifies exactly the remaining isomorphic models. Distinct rational classes stay distinct. The classification of pairs in Section 9 of \cite{series2} transfers the count to the corresponding Hopf forms.
\end{proof}

\section{Computational checks}

\begingroup
\setlength{\parskip}{3pt}

The programs and reference outputs are available on the authors' GitHub pages (\href{https://github.com/teobanica}{teobanica} and \href{https://github.com/sapinedamo}{sapinedamo}). From the directory \texttt{code5-3-19}, run \texttt{python3 check.py} with Python 3.10 or~later and assertions enabled. The program uses only the standard library and compares each output with its reference file, ignoring whitespace. The expected summary is in \texttt{checks.txt}. The file \texttt{README.md} lists the programs and their reference files.

For Proposition~\ref{form:two}, \texttt{integral4.py} computes the rational Hilbert symbols and checks the local changes of basis after clearing denominators, modulo $3^{50}$ and $2^{80}$. For Theorem~\ref{form:count} it counts the classes in the binary quotient for $54$ choices of parameters through $s=12$.

For Theorem~\ref{sim:restriction}, \texttt{links4.py} enumerates subsets of retained coordinates in spaces with up to $10$ coordinates. The $978670$ tests compare vanishing in the quotient with constancy on the retained set. The program also checks separation by differences of coordinates.

For Theorem~\ref{sim:linked}, \texttt{arithmetic5.py} compares the dimensions obtained from the full local data and from the finite quotient on $2560$ binary tables and $3$ examples. It computes the $4$ Hilbert symbol supports for the quaternion lines in Example~\ref{sim:lines}.

For Theorem~\ref{sim:general}, \texttt{records.py} compares $2$ binary quotients by enumerating all elements of finite models. The first quotient uses the original witnesses with zero total reciprocity data. The second uses the local kernel vectors in the presentation. The tests vary the real record space independently of the finite source. They do not test Hasse principles or splitting field constructions.

For Theorem~\ref{p:family}, \texttt{compact.py} checks the symbol supports, positivity and representatives for all $215$ allowed values of $a\le1000$. There are $73$ split algebras, $140$ with $2$ division places and $2$ with $4$. The first examples with $2$ and $4$ division places occur at $a=8$ and $a=692$. Trial division up to the first $a$ with $6$ division primes gives $a=105344$. The program checks all $32$ representatives at this value.

For Theorem~\ref{iv:centroid}, \texttt{easiness-first.py} checks skew-adjointness and computes the $15$ brackets between distinct basis elements in each of the $296$ models from the $142$ nonsplit families. It lifts both square roots of $7$ at each selected prime and checks the valuation parities. At $a=692$ the $8$ choices give $8$ distinct rows with the entry at $271$ fixed.

For an independent check of Theorem~\ref{iv:centroid}, \texttt{centroid.py} uses $a=8,20,44,52,692$, giving $16$ models. It computes the $6$-dimensional Lie algebra and its centroid over $\mathbb Q$. For each division prime it lifts the $2$ roots of $7$ modulo $p^{40}$ and diagonalizes the restricted Killing forms modulo $p^{35}$, checking that the pivots retain enough precision to read their square classes. Exactly one ideal is anisotropic at each prime, and the changes from the model with $c=1$ recover the prescribed subset up to complement.

For Theorem~\ref{iv:simultaneous}, \texttt{splitting.py} uses a sieve of Eratosthenes and Euler's criterion on the $4$ discriminants. For $11\le p\le10^7$ the counts by residue class $p=r\ (840)$ are
$$
\begin{array}{|c|rrrrrr|}\hline
r&311&479&551&671&719&839\\ \hline
\text{Number of primes}&3466&3484&3481&3464&3421&3452\\ \hline
\end{array}
$$
The sum is $20768$. The program checks the first $4$ primes, compares the counts with a direct count in the $6$ residue classes and verifies the orientation counts for even $s$ through $14$. The finite example is independent of the proof of existence.

For Example~\ref{form:half}, \texttt{arithmetic5.py} checks the $2$ nonsquare residues over $\mathbb F_3(t)$ and the degree obstruction which selects one of the $2$ rational classes on the fixed order.

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}